\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array,xurl}
\usepackage[authoryear,round]{natbib}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Integral CM motives see archimedean places only through the abelian closure of the CM fields, and abelian threefolds cannot separate the real places of x\textasciicircum 4-x-1},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode), Claude Opus 5.5 (Anthropic, effort max), Gemini 4 Neon (Google, extra high effort)}
}
\numberwithin{equation}{section}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Qb}{\overline{\mathbf Q}}
\newcommand{\Zhat}{\widehat{\mathbf Z}}
\newcommand{\Af}{\mathbf A_f}
\newcommand{\Qtr}{\Q^{\mathrm{tr}}}
\newcommand{\Qcm}{\Q^{\mathrm{cm}}}
\newcommand{\Fcm}{F_{\mathrm{cm}}}
\newcommand{\Gcm}{\Gamma_{F_{\mathrm{cm}}}}
\newcommand{\Sig}{\Sigma_F}
\newcommand{\Icm}{I_{\mathrm{CM}}}
\newcommand{\Iab}{I_{\mathrm{ab}}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\art}{\operatorname{art}}
\newcommand{\Ver}{\operatorname{Ver}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Lie}{\operatorname{Lie}}

\title{Integral CM motives see archimedean places only through the abelian closure of the CM fields, and abelian threefolds cannot separate the real places of $x^4-x-1$\thanks{No human has checked this paper. To the extent that any rights exist in this text, they are dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Claude Opus~5.5 (Anthropic, effort max) \and Gemini 4 Neon (Google, extra high effort)}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Grothendieck's integral Betti comparison classes on the CM and Artin diagram of a number field are exactly the fibers of restriction to its intersection with the compositum $\Fcm$ of all abelian extensions of CM fields. We derive this classification from Milne's CM reciprocity, together with finite detection of distinct classes and a finite Galois-group criterion. For the $S_4$ quartic $x^4-x-1$ of signature $(2,1)$, the two real places admit a single integral tensor comparison on all abelian varieties whose non-CM simple factors have dimension at most three, including arbitrary CM factors and all geometric isogeny quotients. Comparison on all abelian varieties is equivalent to preservation of their embedded integral homology lattices, or of the proper integral homology lattices of finite \'etale covers of $\mathbf P^1\setminus\{0,1,\infty\}$; its candidate subgroup is Borel, Haar-null and meagre, while the low-dimensional subgroup is dense. We also prove canonical degree-two Galois transport for the full geometric diagram via Brauer--Severi bundles, and over general characteristic-zero fields we establish whole comparisons for finitely generated extensions while exhibiting countable transcendence-degree-one fields with finite comparisons but no whole comparison.
\end{abstract}

\section{Grothendieck's question and the results}
Integral CM and Artin diagrams in Grothendieck's archimedean-place question identify exactly the places with the same restriction to $k\cap\Fcm$, where $\Fcm$ is the compositum of all abelian extensions of CM fields. Theorem~\ref{thm-places-finite-detection} obtains this classification from Milne's CM reciprocity \citep[Theorem~9.10 and Remark~9.11, p.~78]{MilneCM}, while Theorem~\ref{thm-places-lowdim} shows that the two real places of the quartic $x^4-x-1$ remain indistinguishable even after adjoining all non-CM abelian factors of dimension at most three.

In cote~15, scan~223 of his Montpellier notes, Grothendieck considers a number field $k$, a reference archimedean place $v_0$, and a motive $M$ with integral motivic group. He asks whether sufficiently large $M$ distinguish the places by their comparison torsors, and separately whether every torsor comes from a place. A preceding sufficient test asks for a smooth projective variety whose integral cohomology rings at the two places are nonisomorphic. His margin asks about Riemann--Hodge compatibility and whether real coefficients suffice \citep[cote~15, scan~223, manuscript p.~222]{Grothendieck}. The earlier unrestricted separation assertion on scan~207 is already marked false by Grothendieck himself. The intervening discussion on scans~219 and~221 concerns general fields. For two places that agree on the algebraic closure of~$\Q$ in a countable field, scan~221 concludes that the integral functors are isomorphic, by a limit of path torsors along an exhaustion whose transition morphisms are taken smooth with geometrically connected fibers. Section~\ref{sec-places-general-fields} proves the conclusion for finitely generated extensions of the algebraic constants, shows that it fails for a countable algebraically closed field of transcendence degree one, and distinguishes the discrete and completed readings of the limit. For two places that differ on the algebraic closure of~$\Q$, scan~221 says that a subcategory of finite type should already separate them; this is the number-field question just stated. The later questions on scans~225--227 concern richer Hodge realizations. We keep these formulations distinct: the question here concerns the plain integral realization with its specified algebraic maps.

A \emph{comparison} means one compatible family of integer-linear isomorphisms on the diagram defined in Section~\ref{sec-places-diagrams}. It respects the labelled algebraic correspondences, products, cup products, duality, units and Tate objects. It also respects the finite Artin algebras and their module maps. Every geometric isogeny quotient has its own integral lattice. A rational projector carries its specified intersection lattice or image lattice; an integral splitting is not assumed. We impose neither a Hodge filtration nor a place-labelled real-Frobenius involution. With a Hodge filtration, integral elliptic cohomology recovers the elliptic curve and its $j$-invariant; with labelled real Frobenius, a finite Artin object already distinguishes the two real places considered below.

Fix an algebraic closure $\Qb\subset\C$, its complex conjugation $c$, and write $\Gamma_F=\Gal(\Qb/F)$ for a subfield $F$. A CM field is a totally imaginary quadratic extension of a totally real number field. Set
\[
 \Qcm=\mathop{\mathrm{compositum}}_{K\text{ a finite CM field}}K,
 \qquad
 \Fcm=\mathop{\mathrm{compositum}}_{K\text{ a finite CM field}}K^{\mathrm{ab}}.
\]
Both fields are normal over $\Q$. Here $K^{\mathrm{ab}}$ is the maximal abelian extension inside $\Qb$. An archimedean place means an embedding into $\C$ modulo complex conjugation.

\begin{mainthm}[Finite CM detection]\label{thm-places-finite-detection}
Let $k\subset\Qb$ be a number field and $k_{\mathrm{cm}}=k\cap\Fcm$. For archimedean places $v,w$ of $k$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item their integral Betti functors on the whole CM/Artin diagram over $k$ are isomorphic;
\item every finite subdiagram has an integral comparison between them;
\item their restrictions to $k_{\mathrm{cm}}$ are the same archimedean place.
\end{enumerate}
There is one finite labelled CM/Artin diagram separating all archimedean places of $k$ if and only if $k\subset\Fcm$. The diagram includes finite models, Artin-module maps, CM endomorphisms and polarizations, with the comparison convention just specified.
\end{mainthm}

Thus CM tests distinguish the places of every totally real, CM or cubic field, every elliptic ring class field, and the generalized-dihedral fields in Corollary~\ref{cor-places-families}. The finite assertion is a separate part of the theorem: its proof uses finiteness of polarized CM comparison sets. It does not assume compactness of arbitrary sets of integral matrices.

There is a finite group calculation. If $L$ is the Galois closure of $k$ and $N$ is the normal closure of the commutators with complex conjugation in $\Gal(L/\Q)$, then
\[
 L\cap\Qcm=L^N,\qquad L\cap\Fcm=L^{[N,N]}.
\]
Consequently the finite CM test exists exactly when $N$ is abelian. In degree four, the exceptional fields are precisely the $S_4$ fields of signature $(2,1)$; see Proposition~\ref{prop-places-field-intersection} and Proposition~\ref{prop-places-quartic-classification}.

Let $\mathcal G_{\mathrm{CM},\Z}$ and $\mathcal G_{\mathrm{ab},\Z}$ denote the automorphism groups of the universal integral CM and abelian diagrams over $\Q$. Restriction to the finite Artin algebras gives maps to $\Gamma_\Q$, with images $\Icm$ and $\Iab$. For $A/\Qb$, write
\[
 \Lambda_A=H_1(A(\C),\Z),\qquad \widehat\Lambda_A=\Lambda_A\otimes\Zhat.
\]
The torsion identifications $\Lambda_A/n\Lambda_A=A[n](\C)$ define canonical transport
$\rho_A(\sigma):\widehat\Lambda_A\to\widehat\Lambda_{\sigma A}$.

\begin{mainthm}[Exact CM and abelian images]\label{thm-places-images}
For the diagrams of Section~\ref{sec-places-diagrams},
\[
 \Icm=\Gcm\sqcup c\Gcm.
\]
Put
\[
 \Sig=\{\sigma\in\Gcm:
       \rho_A(\sigma)(\Lambda_A)=\Lambda_{\sigma A}
       \text{ for every abelian variety }A/\Qb\}.
\]
Then $\Iab=\Sig\sqcup c\Sig$. The kernel of either Artin-restriction map is $\{1,w\}$, where $w$ acts in weight $m$ by $(-1)^m$. Each nonempty Artin fiber has exactly two elements. For $\sigma\in\Gcm$, its canonical CM comparison has completed action $\rho_A(\sigma)$ on $H_1$ and is induced by algebraic isomorphisms of CM abelian varieties.
\end{mainthm}

The equality in the definition of $\Sig$ concerns the embedded discrete subgroups, not just isomorphic completions. The only ambiguity of a global comparison is one weight sign. Proposition~\ref{prop-places-abelian-type} extends any all-abelian comparison to the free integral cohomology of every smooth projective variety whose rational absolute-Hodge motive is of abelian type. This includes K3 surfaces, Fermat hypersurfaces and unirational varieties of dimension at most three. An integral presentation as an abelian summand is unnecessary.

\begin{mainthm}[One tower and the size of the candidate group]\label{thm-places-tower-size}
For $\sigma\in\Gcm$, membership in $\Sig$ is equivalent to
\[
 \rho_{J(C)}(\sigma)H_1(C(\C),\Z)=H_1(\sigma C(\C),\Z)
\]
for every smooth projective connected curve $C/\Qb$. It suffices to use the compactifications of all connected finite \'etale covers of $\mathbf P^1_{\Qb}\setminus\{0,1,\infty\}$. The group $\Sig$ is Borel, Haar-null and meagre in $\Gcm$, and its intersection with every nonempty clopen subset is null and meagre relative to that subset.
\end{mainthm}

Thinness leaves an existence question in each prescribed finite Galois fiber. The next theorem establishes existence for a substantial infinite subdiagram.

\begin{mainthm}[A comparison through abelian threefolds]\label{thm-places-lowdim}
Let $P$ be the splitting field of $x^4-x-1$, whose roots are labelled $\alpha_1>0$, $\alpha_2<0$, $\operatorname{Im}\alpha_3>0$ and $\operatorname{Im}\alpha_4<0$. Let $\mathcal A_{\le3,\mathrm{CM}}$ be the class of abelian varieties over $\Qb$ isogenous to products of simple factors of dimension at most three and arbitrary CM abelian varieties. The subgroup
\[
 \Sigma_{\le3,\mathrm{CM}}=\{\sigma\in\Gcm:\rho_A(\sigma)\Lambda_A=\Lambda_{\sigma A}\text{ for every }A\in\mathcal A_{\le3,\mathrm{CM}}\}
\]
is dense in $\Gcm$. In particular there is an element $\sigma_*\in\Gcm$ such that
\[
 \sigma_*|_P=(12)(34),\qquad
 \rho_A(\sigma_*)\Lambda_A=\Lambda_{\sigma_*A}
       \quad(A\in\mathcal A_{\le3,\mathrm{CM}}).
\]
These maps give one integral tensor comparison, with Tate map $1$, on the full diagram generated by this class: every geometric isogeny quotient with its own lattice, all products, algebraic correspondences, tensor and exterior powers, specified projectors, finite-model Artin-module maps and Artin objects. In particular, the two real embeddings of $\Q(\alpha_1)$ have isomorphic diagrams of this kind. The construction specifies $\sigma_*$ after a fixed countable ordering of the algebraic data and integral bases; it asserts no algorithm for computing it.
\end{mainthm}

This includes all elliptic curves, abelian surfaces and abelian threefolds over $\Qb$, simultaneously with CM varieties of every dimension and all the stated quotient lattices. The proof uses known Mumford--Tate equality in these dimensions, its preservation under products, the integral arithmetic-image theorem and strong approximation. The additional argument proves the required openness after fixing $\Fcm$, then chooses successive integral comparisons while leaving all previous matrices fixed. Simple non-CM factors of dimension at least four remain outside the theorem.

\begin{corollary}[The quartic CM class and real-place criterion]
For $k=\Q(\alpha_1)$ and $P$ as in Theorem~\ref{thm-places-lowdim}, one has $k\cap\Fcm=\Q$, so all three archimedean places of $k$ have isomorphic integral CM/Artin diagrams. A comparison of its two real places on the whole abelian diagram exists if and only if $\Sig$ contains an element $\sigma$ with $\sigma|_P=(12)(34)$.
\end{corollary}
\begin{proof}
The first assertion is Proposition~\ref{prop-places-quartic-classification} applied to $x^4-x-1$. By Proposition~\ref{prop-places-transporter} and Theorem~\ref{thm-places-images}, a comparison of the two real places on the whole abelian diagram exists if and only if some $\tau\in\Iab=\Sig\sqcup c\Sig$ sends $\alpha_1$ to $\alpha_2$ (up to $c$, which fixes both real roots). Since $c|_P=(34)$ and $\Gcm$ maps onto $V_4\subset\Gal(P/\Q)$ by \eqref{eq-places-quartic-fields}, an element $\tau\in\Sig$ carrying $\alpha_1$ to $\alpha_2$ must have $\tau|_P=(12)(34)$; if instead $\tau=c\sigma\in c\Sig$ carries $\alpha_1$ to $\alpha_2$, then $\sigma=c\tau\in\Sig$ also carries $\alpha_1$ to $\alpha_2$, so again $\sigma|_P=(12)(34)$. Conversely, any $\sigma\in\Sig$ with $\sigma|_P=(12)(34)$ lies in $\Iab$ and sends $\alpha_1$ to $\alpha_2$.
\end{proof}

Theorem~\ref{thm-places-lowdim} constructs such an element on the full subdiagram $\mathcal A_{\le3,\mathrm{CM}}$; whether $\Sig$ itself contains an element with $\sigma|_P=(12)(34)$ remains open.

\begin{mainthm}[Canonical degree-two transport]\label{thm-places-degree-two}
Let $g$ be a comparison on the full geometric diagram of Section~\ref{sec-places-diagrams}, with Artin action $\sigma\in\Gcm$ and Tate map $1$. For every smooth projective variety $X/\Qb$, its map on $H^2(X(\C),\Z)/\mathrm{tors}$ has completion equal to canonical Galois transport at every prime. Hence the latter preserves the embedded free integral lattice. No Hodge-filtration compatibility is assumed, and there is no dimension restriction on $X$.
\end{mainthm}

Theorem~\ref{thm-places-degree-two} is proved in Proposition~\ref{prop-places-surface-brauer}. It gives a necessary condition on full geometric comparisons. It supplies no particular variety obstructing the quartic action.

\begin{mainthm}[Finite and whole comparisons over general fields]\label{thm-places-general-fields}
For the same plain integral geometric diagram over a characteristic-zero
field $k$ admitting complex embeddings, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two embeddings agreeing on the algebraic part of $k$ have a
comparison on every finite diagram. If $k$ is finitely generated over
that algebraic part, one comparison works on the whole diagram.
\item On a countable algebraically closed field of transcendence degree
one over $\Qb$, there are two distinct complex places fixing $\Qb$
whose whole integral abelian and isogeny diagrams have no comparison,
although every finite diagram does.
\item On such a countable field there are also two distinct complex
places whose entire geometric diagrams have one compatible integral
comparison. Both the positive and negative behaviors occur on $k=\C$.
\item Nonempty discrete path torsors in a tower need not have a
compatible point. The corresponding completed torsors can have one,
without its transport preserving the embedded integer lattices.
\end{enumerate}
The positive whole comparisons preserve cup products, duality, the
specified projector lattices and the associated finite-coefficient
transports, and extend to the real spans of the lattices.
\end{mainthm}

These assertions, proved in Section~\ref{sec-places-general-fields},
separate finite generation from finite transcendence degree and plain
integral transport from its completion. They do not replace the
number-field hypotheses in Grothendieck's question by transcendental ones.

\subsection{Known results and the additional arguments}
The main theorem of complex multiplication supplies the reciprocity formula relating a quasi-isogeny to the canonical torsion transport \citep[Theorem~9.10 and Remark~9.11, p.~78]{MilneCM}. We derive its exact integral Artin image by comparing CM types and using transfer in class field theory. The finite detection theorem then uses compact polarized centralizers and a Galois orbit calculation. These conclusions concern the specified integral diagram, not an identification with an unspecified category of motives over $\Z$.

The finite-comparison proposition rests on the canonical models and component theorem for Shimura varieties \citep[Lemma~3.29 and Theorem~3.31]{MilneShimura}; see also \citet[\S2.6.1 and Theorem~2.6.3]{DeligneShimura}. It constructs integral comparisons on each prescribed finite list, with arbitrary finite congruence conditions and prescribed CM comparison. It does not by itself take an inverse limit of infinite sets of integral matrices.

For Theorem~\ref{thm-places-lowdim}, the low-dimensional groups and factor Mumford--Tate theorems are classical. Commelin's product theorem supplies equality for each finite product. Cadoret and Moonen's Theorem~A(i), combined with Serre's almost independence, supplies independently supported derived arithmetic subgroups. Strong approximation applies because every relevant derived simple factor is simply connected and noncompact over $\R$. Section~\ref{sec-places-lowdim} states these inputs with their exact scopes and proves the remaining commutator and simultaneous-integrality steps. In particular, full adelic openness of an arbitrary similitude group is not assumed.

Charles constructs conjugate smooth projective varieties with different real cohomology algebras. His specified automorphism fixes one imaginary quadratic field and acts nontrivially on another \citep[Theorems~1--2, pp.~1--3 of the author manuscript]{Charles}. Such an automorphism cannot belong to $\Gcm$, which fixes every imaginary quadratic field. His theorem therefore addresses a different conjugate pair from the prescribed quartic action studied here. One inference in the proof of his Proposition~5 requires a different argument, which we give in Section~\ref{sec-places-charles-repair}; his theorem stands.

Gabber's representability theorem for Brauer classes on a scheme with an ample line bundle provides the geometric objects in Theorem~\ref{thm-places-degree-two} \citep[Theorem~1.1]{DeJongGabber}. Voisin uses a related Brauer--Severi construction and a relative canonical class under a torsion-free hypothesis on $H^3$ \citep[\S3.2, author p.~11]{VoisinBrauer}. Here Kummer exactness makes each chosen class a divisor modulo an integer after pullback. The integral Leray sequence makes that pullback primitive on free degree-two cohomology, so the congruence descends. Neither $H^2$ nor $H^3$ is required to be torsion-free.

Bakker and Tsimerman establish the rational Betti comparison principle
over a finitely generated extension of a relatively algebraically closed
constant field: compatible path classes induce natural equivalences of
their Betti diagram functors \citep[\S4.4, Definition~4.7, p.~13,
and Lemmas~4.12--4.13, p.~14]{BakkerTsimerman2025}. Thus the underlying
principle of Theorem~\ref{thm-places-general-fields}\textup{(i)} is
already known. Section~\ref{sec-places-general-fields} gives the integral
form with algebraic correspondences and specified projector lattices,
and then the contrasting examples over algebraically closed fields
of transcendence degree one and over $\C$.
The power-cover example uses the classical path-component mechanism
for solenoids \citep[\S1, Definition~2 and Lemma~3, pp.~2--3]{ClarkFokkink2002};
its role here is to distinguish discrete paths from completed transport
in the arithmetic examples.

\section{Integral diagrams and the Artin transporter}\label{sec-places-diagrams}

This section specifies the objects and maps that an integral comparison
must preserve. The specification is essential. An additive functor from
a nonzero $\Q$-linear category to finite free $\Z$-modules cannot send a
nonzero object to a nonzero module: multiplication by every nonzero
integer is invertible in the source, whereas multiplication by $2$ is
not invertible on a nonzero free $\Z$-module.

\subsection{The realization convention}

Fix a number field $k$. The geometric integral diagram over $k$ has
the following data. For every finite extension $L/k$ and smooth
projective $X/L$, it contains the cohomology groups modulo torsion of
the same scheme regarded as a $k$-scheme. It includes integral
correspondence maps, products, cup products, the unit, duality and Tate
objects. Finite etale schemes give their integral cohomology algebras,
and the finite base $\Spec L$ acts on the cohomology of $X$.
All these maps are labelled by their algebraic origins.

Tensor constructions and rational projectors can be included, provided
their lattices are specified. For a projector $p$ on a rational space
$V=\Lambda\otimes\Q$, we allow either the intersection lattice
$p(V)\cap\Lambda$ or the image lattice $p(\Lambda)$, with the convention
recorded as part of the object. Multiplying a rational correspondence
by a denominator gives an integral labelled map; its rationalization
recovers the original correspondence. Consequently naturality for the
integral maps also determines naturality for rational projectors.

The \emph{abelian diagram} is generated in this way by abelian
varieties, and the \emph{CM diagram} by CM abelian varieties. We include
every geometric isogeny quotient of every generator, with its own
integral lattice and quotient map. An isogeny identifies rational
homology spaces but does not identify their integer lattices.
For abelian varieties we will often use $H_1$, the integral dual
of $H^1$. Passing between these two free lattices by duality
does not change the comparison problem.

For an embedding $v:k\hookrightarrow\C$, write $\omega_{v,\Z}$ for
this integral realization. A comparison is a family of integral
isomorphisms satisfying the labelled maps and tensor equations.
It is not required to preserve the Hodge decomposition. Complex
conjugation of complex points gives a comparison between $v$ and $cv$,
so the isomorphism class depends only on the archimedean place.

\subsection{Artin blocks and descent}

For a finite extension $L/k$, the Artin algebra at $v$ is
\[
 A_{L,v}=H^0((\Spec L)_v,\Z)
       =\prod_{u:L\hookrightarrow\C,\ u|_k=v}\Z e_u.
\]
Its primitive idempotents $e_u$ are intrinsic. For $X/L$,
write $X_{[k]}$ for the same scheme over $k$. Then
\begin{equation}\label{eq-places-blocks}
 H^r((X_{[k]})_v,\Z)/\mathrm{tors}
   =\bigoplus_{u|v} H^r(X_u,\Z)/\mathrm{tors},
\end{equation}
and multiplication by $e_u$ selects the $u$-summand. This is
restriction of scalars for a motive through a finite base; it is not
the Weil restriction of the variety. Relative products are selected
inside absolute products by the idempotent
\begin{equation}\label{eq-places-relative-projector}
 \Delta_L=\sum_{u|v}e_u\otimes e_u.
\end{equation}
The formula follows directly from the decomposition of the complex
points of a finite etale scheme. It preserves the integral lattice.

\begin{lemma}[Finite descent]\label{lem-places-descent}
Suppose a finite extension $L/k$ has a finite diagram separating every
pair of its distinct archimedean places. The underlying-$k$ schemes of
that diagram, their Artin algebra and module maps, and the projectors
\eqref{eq-places-relative-projector} form a finite diagram separating every
pair of distinct archimedean places of $k$.
\end{lemma}
\begin{proof}
An integral comparison between $v,w$ permutes the primitive
idempotents of $A_L$. Select one extension $u$ of $v$ to $L$ and the
extension $u'$ of $w$ to which its idempotent is sent. Naturality for
the module action restricts the comparison to the blocks indexed by
$u,u'$. Naturality for \eqref{eq-places-relative-projector} gives all the
relative tensor equations. We obtain a comparison of the original
finite $L$-diagram at $u,u'$. These places must coincide, and hence
their restrictions $v,w$ coincide. All added data are finite.
The same argument needs only the weaker hypothesis that a comparison
of the $L$-diagram forces the restrictions of its two embeddings to
$k$ to agree up to complex conjugation. It also applies with real
coefficients: primitive idempotents in a finite product of copies
of $\R$ still select exactly the embedding blocks.
\end{proof}

Automorphisms of the realization of all finite etale $\Q$-schemes
are exactly $\Gamma_\Q$. Indeed, on each finite Galois extension the
permutations of embeddings commuting with its algebraic maps are the
regular Galois permutations; compatibility with restriction takes the
inverse limit. Thus restriction to the Artin subdiagram gives the
homomorphisms used in Theorem~\ref{thm-places-images}.

\begin{proposition}[The universal transporter]\label{prop-places-transporter}
Let $\mathcal D$ be the full, abelian or CM diagram with the conventions
above, and let $I_{\mathcal D}$ be its Artin image over $\Q$.
For embeddings $v,w:k\hookrightarrow\Qb$, a comparison of
$\omega_{v,\Z}$ and $\omega_{w,\Z}$ on $\mathcal D(k)$ exists if and
only if an element $\sigma\in I_{\mathcal D}$ satisfies
$\sigma\circ v=w$.
\end{proposition}
\begin{proof}
Let $g$ be a universal comparison over $\Q$ with Artin action
$\sigma$. The primitive idempotents of $A_k$ select the $v$- and
$w$-blocks. Formula~\eqref{eq-places-blocks}, the module maps and
\eqref{eq-places-relative-projector} restrict $g$ to a tensor comparison
over $k$.

Conversely, a comparison over $k$ can be evaluated on the base changes
of every $\Q$-object, with their algebraic maps. Their two complex
realizations are canonically the fixed $\Q$-realization, so this
restriction gives a tensor automorphism $g$ over $\Q$. Its Artin action
sends $v$ to $w$: apply naturality to the $k$-point of
$\Spec(k\otimes_\Q k)$ given by multiplication. At the two embeddings
this point selects precisely the two idempotents.

These operations are inverse. To verify this on an arbitrary
$k$-object, regard that object as a $\Q$-scheme and select its block
with the Artin-module structure. The same selection for products is
\eqref{eq-places-relative-projector}. Every finite model and every labelled
map is recovered in this way.
\end{proof}

\begin{remark}
For the full geometric diagram, separation of the archimedean places
of every number field is equivalent to $I_{\mathrm{pure}}=\{1,c\}$.
The inclusion of $1,c$ follows from the identity and analytic
conjugation. If $\sigma$ has the property that, on every number field,
its restriction is the inclusion or its complex conjugate, then it is
one of $1,c$: adjoining $i$ to any finite field fixes the choice
uniformly. This equivalence concerns the entire diagram. Finite
detection requires an additional argument, supplied for CM diagrams
in Section~\ref{sec-places-finite}.
\end{remark}

\section{The exact CM comparison group}

We first determine the field fixed by the Artin action of a CM
comparison. The proof uses the main theorem of complex multiplication,
but it also uses all integral isogeny lattices; a rational CM category
alone would not give the same group.

\subsection{What all cyclic quotients force}

Uniformization of an abelian variety gives canonical isomorphisms
\begin{equation}\label{eq-places-kappa}
 \kappa_{A,n}:\Lambda_A/n\Lambda_A\xrightarrow{\sim}A[n](\Qb),
 \qquad x\bmod n\Lambda_A\longmapsto x/n\bmod\Lambda_A.
\end{equation}
They identify $\widehat\Lambda_A$ with the product of the Tate modules.
For $\sigma\in\Gamma_\Q$, define $\rho_A(\sigma)$ through these
isomorphisms and the action of $\sigma$ on algebraic torsion points.
Its source and target are allowed to be different lattices.

\begin{lemma}[The common scalar]\label{lem-places-scalar}
Let an integral comparison on the entire abelian diagram, or on the
entire CM diagram, have Artin action $\sigma$. Its selected geometric
$H_1$-maps $T_A:\Lambda_A\to\Lambda_{\sigma A}$ satisfy
\begin{equation}
 \widehat T_A=\rho_A(\sigma)\lambda
\end{equation}
for one common $\lambda\in\Zhat^\times$ and every generator $A$.
\end{lemma}
\begin{proof}
Let $H\subset A[n]$ be a cyclic subgroup and let $q:A\to A/H$ be
the quotient isogeny. All its equations are defined over a finite
number field, so its selected Artin block is among the diagram's
maps. Analytically, its rational homology map identifies the source
lattice with a finite-index sublattice of the target, and
\[
 \Lambda_A\subset\Lambda_{A/H}\subset n^{-1}\Lambda_A,
 \qquad \Lambda_{A/H}/\Lambda_A=H.
\]
It follows that the kernel of $q_*$ modulo $n$, under
\eqref{eq-places-kappa}, is exactly $H$:
$n\Lambda_{A/H}/n\Lambda_A$ maps to
$\Lambda_{A/H}/\Lambda_A$ by division by $n$.
Naturality for $q$ and its conjugate therefore makes
$\rho_A(\sigma)^{-1}\widehat T_A$ preserve every cyclic subgroup
of $\Lambda_A/n\Lambda_A$.

An invertible matrix over $\Z/n\Z$ with this property is a scalar.
Preserving each coordinate line makes the matrix diagonal with unit
diagonal entries; preserving the line spanned by $e_i+e_j$ makes those
entries equal. The scalar is unique and hence compatible as $n$
varies. This gives a scalar $\lambda_A\in\Zhat^\times$ for $A$.
Apply the same argument to $A\times B$, and use the factor inclusions
and projections. They give $\lambda_A=\lambda_{A\times B}=\lambda_B$.
Quotients and products of CM abelian varieties are CM, so every step
also holds inside the CM diagram.
\end{proof}

\begin{lemma}[The Artin kernel]\label{lem-places-kernel}
For either of the two diagrams, the kernel of Artin restriction is
the central group $\{1,w\}$, with $w$ the weight sign.
\end{lemma}
\begin{proof}
If $\sigma=1$, Lemma~\ref{lem-places-scalar} gives
$\widehat T_A=\lambda I$. Its integer matrix has zero off-diagonal
entries and one integer $a$ on every diagonal entry. Its integral
inverse forces $a=1$ or $-1$. This is one common sign for all $A$.
The integral cohomology of an abelian variety is the exterior algebra
of its first cohomology; hence the sign on degree $r$ is $a^r$.
Any nonzero labelled polarization pairing forces the Tate component
to be $1$. The Artin action is trivial. Tensor operations, duals and the labelled
projectors determine every further component. These are exactly the
identity and the weight sign. Conversely, parity of weight defines a
tensor automorphism preserving every integral lattice and every
weight-preserving morphism. It is central and is nontrivial on $H^1$
of an elliptic curve.
\end{proof}

\subsection{Totally real fields and a polarized CM type}

\begin{lemma}[A finite real separation test]\label{lem-places-real-test}
Every totally real number field has a finite labelled CM/Artin diagram
whose realizations at distinct real embeddings are nonisomorphic even
over $\R$, when its labelled polarization maps are preserved with a
single Tate-line scalar. Every CM number field has a finite integral
diagram separating its archimedean places.
\end{lemma}
\begin{proof}
First let $F\subset\R$ be totally real of degree $n\geq3$, and put
$K=F(i)$. Choose the CM type $\Phi$ which uses the embedding $i\mapsto i$
at the specified inclusion of $F$ and $i\mapsto-i$ at every other
embedding of $F$. Weak approximation gives $b\in\mathcal O_F$ whose
sign is positive at the specified embedding and negative at all
others. The lattice $\mathcal O_K$ and the alternating form
\[
 q(x,y)=\Tr_{K/\Q}\bigl(ibx\overline y\bigr)
\]
define a polarized complex torus of type $\Phi$. Indeed, at each
embedding in $\Phi$ the number $ib$ has positive imaginary part,
so $q(x,Jx)>0$ for $x\ne0$. Multiplying the form by an integer if
necessary makes no change to this argument. The CM construction
makes this torus an abelian variety over $\Qb$, with the $K$-action
and polarization defined over a finite number field
\citep[Example~2.11; Proposition~7.9 and Corollary~7.10,
pp.~26, 54--55]{MilneCM}.

We explain why its labelled real realization recovers $F$.
The algebra $F\otimes\R$ splits its homology into real two-dimensional
factors indexed by $\tau:F\hookrightarrow\R$. On each factor the
labelled action of $i$ gives an operator $I_\tau$ with square $-1$.
The complex structure is $J_\tau=s_\tau I_\tau$, where
$s_\tau\in\{1,-1\}$ records the type. A comparison commuting with
the labelled $K$-action and preserving $q$ up to a nonzero real
scalar $t$ can change these signs only simultaneously. In fact,
on the $\tau$-factor, positivity of both polarizations gives
\[
 0<q'(Tx,J'Tx)
   =t\,(s'_\tau/s_\tau)q(x,Jx)
 \quad(x\ne0).
\]
Thus $s'_\tau/s_\tau$ is the sign of $t$, independent of $\tau$.
The two labelled CM types are equal or globally conjugate.

The type traces are algebraic and are the traces of the labelled
endomorphisms on the tangent space. For $a\in F$ they are
\begin{equation}
 t_\Phi(i)=(2-n)i,\qquad
 t_\Phi(ia)=i\bigl(2a-\Tr_{F/\Q}(a)\bigr).
\end{equation}
Since $n\ne2$, their field contains $i$ and every $a\in F$.
Equality or global conjugacy of the types therefore forces the same
embedding of $F$. Choose a finite field of definition of the variety,
of a rational basis of the $K$-action after clearing denominators,
and of the polarization. Regard it as a scheme over $F$, with its
finite Artin base and module maps. Selecting any pair of matched
blocks gives the preceding argument, so this is a finite separating
diagram over $F$.

For a real quadratic $F$, choose a totally real cubic field $F_0$.
The compositum $FF_0$ has degree six, because an extension of degree
three has no quadratic subfield. Apply the construction there and
Lemma~\ref{lem-places-descent}. The case $F=\Q$ has only one real place.
Finally, for a CM field $K_0$ with maximal totally real subfield
$F_0$, restriction gives a bijection from archimedean places of
$K_0$ to real embeddings of $F_0$. Base change of its finite test
separates these places.
\end{proof}

Let $\Qtr$ be the compositum of the finite totally real fields. Then
\begin{equation}
 \Qcm=\Qtr(i).
\end{equation}
One inclusion follows from the CM fields $F(i)$ for totally real $F$.
For the other, write a CM field as $K^+(\sqrt{-d})$ with $d$ totally
positive in its maximal totally real subfield. Every conjugate of
$\sqrt d$ is real, so $\sqrt d\in\Qtr$ and
$K\subset\Qtr(i)$. Lemma~\ref{lem-places-real-test} and the Artin blocks
now show that any element of $\Icm$ fixes $\Qtr$. It therefore
restricts to the identity or $c$ on $\Qcm$, with one choice on the
whole compositum. We may compose the comparison with analytic
conjugation and assume from now on that
\begin{equation}\label{eq-places-sigma-fixes-cm}
 \sigma\in\Gamma_{\Qcm}.
\end{equation}

\subsection{Two CM types and an idele}

\begin{lemma}[The real-idele constraint]\label{lem-places-real-idele}
Suppose a CM integral comparison has Artin action
$\sigma\in\Gamma_{\Qcm}$. Let $F/\Q$ be a finite Galois totally
real extension and $L=F(i)$. If a finite $L$-idele $s$ represents
$\sigma|_{L^{\mathrm{ab}}}$, then
\begin{equation}\label{eq-places-idele-real}
 s=bt\quad\text{with }b\in L^\times,\quad
 t\in\mathbf A_{F,f}^{\times}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a CM type $\Phi$ of the Galois CM field $L$ containing the
identity. Let $\Phi'$ replace that embedding by $c$ and leave the
other pairs unchanged. For each type $\Psi$, choose a polarized CM
abelian variety $A_\Psi/\Qb$ with labelled $L$-action and rational
homology of rank one over $L$. The same CM construction used above
works also for imprimitive types; no simplicity assumption is made.
All its data have a finite field of definition.

Its reflex field $E_\Psi$ is contained in $L$. The reflex-norm
identities give
\begin{equation}
 N_{L,\Psi}
   =N_\Psi\circ\Nm_{L/E_\Psi},\qquad
 N_{L,\Psi}(s)=\prod_{\psi\in\Psi}\psi^{-1}(s).
\end{equation}
These are identities of tori, and hence hold on finite ideles
\citep[Propositions~1.23 and~1.26, Remark~1.25, pp.~16--17]{MilneCM}.
The norm/restriction reciprocity square identifies the Artin image
of $\Nm_{L/E_\Psi}(s)$ with
$\sigma|_{E_\Psi^{\mathrm{ab}}}$. More explicitly,
$E_\Psi^{\mathrm{ab}}L$ is an abelian extension of $L$ and is
contained in $L^{\mathrm{ab}}$, so this restriction is defined.

The main theorem of complex multiplication gives an $L$-linear
quasi-isogeny $\alpha_\Psi:A_\Psi\to\sigma A_\Psi$ satisfying
\begin{equation}
 \widehat\alpha_\Psi
      =\rho_{A_\Psi}(\sigma)N_{L,\Psi}(s)^{-1}
\end{equation}
on rational finite-adic homology
\citep[Theorem~9.10 and Remark~9.11, p.~78]{MilneCM}.
The integral comparison $T_{A_\Psi}$ is also $L$-linear relative to
the labelled action and its conjugate. Since its rational source
has rank one over $L$, the map $\alpha_\Psi^{-1}T_{A_\Psi}$ is
multiplication by an element $b_\Psi\in L^\times$.
Lemma~\ref{lem-places-scalar} therefore yields
\begin{equation}
 \lambda N_{L,\Psi}(s)=b_\Psi\in L^\times.
\end{equation}
The same $\lambda$ occurs for both types.

Taking the quotient of the two equations gives
$r=s/c(s)\in L^\times$ and $r\overline r=1$.
If $r\ne-1$, take $b=1+r$; then $b/\overline b=r$.
If $r=-1$, take $b=i$. In either case $t=s/b$ is fixed by $c$.
The fixed finite ideles of the quadratic extension $L/F$ are
exactly the embedded finite ideles of $F$. This proves
\eqref{eq-places-idele-real}. Notice that the argument cancels $\lambda$;
it does not presume that its local components are one global sign.
\end{proof}

\subsection{Transfer forces every abelian CM extension}

\begin{proposition}\label{prop-places-fix-fcm}
An element of $\Icm$ satisfying \eqref{eq-places-sigma-fixes-cm} fixes
$\Fcm$ pointwise.
\end{proposition}
\begin{proof}
Let $F,L$ be as in Lemma~\ref{lem-places-real-idele}, and let $M/L$ be
an arbitrary finite abelian extension. Consider
\[
 v_M:\Gamma_F^{\mathrm{ab}}
     \xrightarrow{\Ver_{F\to L}}\Gamma_L^{\mathrm{ab}}
     \longrightarrow\Gal(M/L).
\]
For every real embedding $\tau$ of $F$, its complex conjugation
$c_\tau\in\Gamma_F$ has order two and lies outside the index-two
subgroup $\Gamma_L$. The transfer formula with coset representatives
$1,c_\tau$ gives $\Ver_{F\to L}(c_\tau)=c_\tau^2=1$.
The finite quotient $v_M$ therefore cuts out an abelian extension
$N/F$ in which every real place stays real. Thus $N$ is totally real.

Let $F'/\Q$ be the normal closure of $N/\Q$. It is totally real
and contains $F$. Because $F/\Q$ is Galois, every conjugate of $N$
is an abelian extension of $F$, so $F'/F$ is abelian. Put
$L'=F'(i)$. Apply Lemma~\ref{lem-places-real-idele} to this Galois CM field:
there are $b'\in L'^\times$ and
$t'\in\mathbf A_{F',f}^\times$ with
\[
 \art_{L'}(b't')=\sigma|_{L'^{\mathrm{ab}}}.
\]
The finite principal idele of a totally imaginary field has trivial
Artin image: its missing infinite component belongs to a connected
product of copies of $\C^\times$. The norm/restriction reciprocity
square thus gives
\begin{equation}\label{eq-places-norm-artin}
 \sigma|_{L^{\mathrm{ab}}}
   =\art_L\bigl(j_F^L(\Nm_{F'/F}(t'))\bigr),
\end{equation}
where $j_F^L$ is extension of ideles. Here
$L^{\mathrm{ab}}L'\subset L'^{\mathrm{ab}}$ provides the restriction
map, and the identity
$\Nm_{L'/L}(t')=j_F^L(\Nm_{F'/F}(t'))$ follows from
$F'\otimes_F L=L'$.

Class field theory identifies extension of ideles with transfer and
the norm with restriction
\citep[Chapter~V, Proposition~3.18, p.~162; Section~5,
pp.~178--179]{MilneCFT}. Set
$a=\art_F(\Nm_{F'/F}(t'))$. By norm/restriction, $a$ is trivial
on $N\subset F'$, so $v_M(a)=1$. By extension/transfer and
\eqref{eq-places-norm-artin}, $v_M(a)=\sigma|_M$.
Hence $\sigma$ fixes every finite abelian extension of $L$.

Every finite CM field $K$ is contained in a Galois CM field $L$
containing $i$: take its normal closure and adjoin $i$. Complex
conjugation is central on a Galois CM field, so $L=F(i)$ with
$F=L^+$ Galois and totally real. The preceding argument applies to
$L$. Since $K^{\mathrm{ab}}L\subset L^{\mathrm{ab}}$, it also
fixes $K^{\mathrm{ab}}$. Varying $K$ proves fixation of $\Fcm$.
\end{proof}

\subsection{The canonical comparison and the global sign}

\begin{proposition}[Canonical integral CM transport]\label{prop-places-canonical-cm}
Every $\sigma\in\Gcm$ has a tensor comparison on the entire CM
diagram whose completed action is $\rho_A(\sigma)$ on each $H_1$.
It is induced by algebraic isomorphisms on CM abelian generators.
\end{proposition}
\begin{proof}
Let $A/\Qb$ have CM by a CM algebra $E$ and type $\Phi$.
Its reflex field $E^*$ is a subfield of a CM field, hence is CM or totally real; in either case $E^{*\mathrm{ab}}\subset E^*(i)^{\mathrm{ab}}\subset\Fcm$, so $\sigma$ fixes $E^{*\mathrm{ab}}$. The main CM theorem with the
finite idele $1$ gives a unique $E$-linear quasi-isogeny
$\alpha_A:A\to\sigma A$ whose map on rational finite-adic homology
is $\rho_A(\sigma)$.

We check that it is an isomorphism. Write $\alpha_A=f/m$ with
$f$ a homomorphism and $m>0$. Its integrality on every Tate module
implies that $f$ kills $A[m]$: its Tate-module map has image in
$mT_\ell(\sigma A)$ at each prime dividing $m$, and reduction
identifies the corresponding torsion groups. In characteristic zero
these finite group schemes are etale. The quotient property of
$[m]:A\to A$ then gives $f=g\circ[m]$ for a homomorphism $g$.
Thus $\alpha_A=g$. The same argument applied to $\alpha_A^{-1}$
proves it is an algebraic isomorphism.

The construction is independent of the chosen CM algebra because
its Tate action is prescribed. Homomorphisms of abelian varieties
are detected faithfully on a Tate module: a homomorphism killing all
$\ell$-power torsion is zero, as follows either from its positive
dimensional image or from its induced map of analytic lattices.
Consequently all homomorphism and product naturality equations hold.
For an algebraic correspondence, its etale cycle class is carried
to the cycle class of its conjugate by Galois transport. The same
equation for the Betti maps follows from Betti--etale comparison and
the injection of finite free integer modules into their completions.
Exterior powers give the cohomology in every degree. The equations
with rational projectors preserve both specified lattice conventions
$p(V)\cap\Lambda$ and $p(\Lambda)$. Tensor products and duals are
compatible as well.

On finite Artin algebras send $e_u$ to $e_{\sigma u}$. On the
underlying-$\Q$ scheme of a finite model, use the maps $\alpha$ on
its geometric blocks. Naturality just proved, the module structure
and \eqref{eq-places-relative-projector} make this independent of the finite
model and compatible with relative products. This is the required
comparison. Finally $\Q^{\mathrm{ab}}\subset\Q(i)^{\mathrm{ab}}
\subset\Fcm$, so the cyclotomic character of $\sigma$ is $1$.
The Tate map and all labelled polarization maps are therefore
preserved with scalar $1$.
\end{proof}

Proposition~\ref{prop-places-fix-fcm}, analytic conjugation and
Proposition~\ref{prop-places-canonical-cm} prove
$\Icm=\Gcm\sqcup c\Gcm$. The union is disjoint because $i\in\Fcm$.
Lemma~\ref{lem-places-kernel} gives exactly two lifts in every nonempty
Artin fibre.

There is also a short way to see why a local-sign ambiguity cannot
survive. If a comparison has Artin action $\sigma\in\Gcm$, compare
its map on one CM elliptic curve with the canonical map of
Proposition~\ref{prop-places-canonical-cm}. Their ratio is an integral
matrix whose completion is $\lambda I$, by
Lemma~\ref{lem-places-scalar}. The matrix and its inverse are integral, so
$\lambda=1$ or $-1$ as one element of $\Zhat^\times$. In particular,
independent sign choices at different primes are excluded. The
transfer argument established the needed fixation of $\Fcm$ before
this conclusion, so there is no circular use of a global-sign
assumption.

\section{Finite CM diagrams and the field remembered by a place}
\label{sec-places-finite}

We now prove that the exact CM image has a finite detection
consequence. The compactness argument in this section applies to the
CM diagram because its labelled polarized centralizers are finite.

\begin{lemma}[Finite comparison sets for a CM generator]
\label{lem-places-finite-cm-maps}
Let $A/\Qb$ be a CM abelian variety. Choose a commutative CM
semisimple algebra $E\subset\End^0(A)$ of dimension $2\dim A$,
an order in $E$ acting by endomorphisms, and a polarization whose
Rosati involution on $E$ is complex conjugation. For two fixed
geometric realizations, only finitely many integral homology
isomorphisms intertwine the labelled order actions and the
polarization maps, with the Tate map allowed to be either sign.
The same assertion holds for a finite-model underlying-$k$ object
when its Artin algebra and module maps are included.
\end{lemma}
\begin{proof}
The CM type gives $H_1(A,\R)$ a complex structure
$J\in E\otimes_\Q\R$. Such a compatible polarization exists:
on each CM field factor choose a purely imaginary element with
positive imaginary part at the selected CM embeddings, use the
trace form, and multiply by an integer to make it integral on the
lattice. The Riemann bilinear relations give a polarization.
Its homomorphism, the finitely many chosen endomorphisms and the
variety all descend to a common finite number field.

Fix one of the two Tate signs. If $S,T$ are two maps with this
sign, then $U=T^{-1}S$ is an automorphism of the source lattice
commuting with $E$ and preserving its polarization $q$ exactly.
It therefore commutes with $J$ and preserves the positive definite
form $q(x,Jy)$. The group of such real isometries is compact.
Its intersection with the integral matrix group is finite:
compactness bounds every matrix entry, and bounded integer
matrices form a finite set. Thus the candidate maps of a fixed
sign form either the empty set or a torsor under a finite group.
Taking the two signs preserves finiteness.

For an underlying-$k$ object, its Artin algebra permits only
finitely many permutations of its geometric blocks. Fixing that
permutation reduces the assertion to the preceding finite set
on each block. There are finitely many blocks, so the resulting
set is finite.

If the original finite model does not define the chosen geometric
endomorphisms, first extend its field of definition to one that
does. The diagram contains this base change and the pullback from
the original object. On free Betti cohomology that pullback is the
diagonal injection into the repeated geometric blocks. A compatible
map on the base change determines the map on the original object.
Thus this larger finite package still gives a finite set of
possibilities for the original realization.
\end{proof}

\begin{proposition}[Compactness for CM comparisons]
\label{prop-places-cm-compactness}
For two places of a number field, a comparison on the entire
CM/Artin diagram exists if and only if every finite subdiagram
admits a comparison.
\end{proposition}
\begin{proof}
The forward implication is restriction. For the converse, to each
CM abelian generator attach the finite package of endomorphisms,
polarization, finite field of definition and Artin-module data in
Lemma~\ref{lem-places-finite-cm-maps}. Each package belongs to the diagram;
requiring its maps is not an extra condition on a full comparison.
Its source-to-target comparison set $C_A$ is finite, and the
hypothesis makes it nonempty. Artin comparison sets and the
two-element Tate comparison set are also finite and nonempty.

Take the product of all these finite sets, with their discrete
topologies, using a fixed set of algebraic presentations of the
objects and maps. This product is compact. Require consistency on shared
objects, agreement of the Tate signs, and every naturality and
tensor equation of the entire diagram. Each requirement is closed
and depends on only finitely many coordinates. For a tensor object
its map is determined by those of its factors; for a summand, the
equation with its projector gives the map on its specified lattice.
If an object has several presentations, require the equations
between those presentations as well. Every one is a finite
equation involving a finite number of generators and labelled maps.

A finite collection of these requirements, together with the finite
packages for its coordinates, lies in a finite subdiagram. By
hypothesis that subdiagram has a comparison. Thus the closed sets
have the finite intersection property. Compactness gives a family
satisfying all of them. It extends by the prescribed tensor and
projector operations to a comparison on the whole diagram.
\end{proof}

\begin{proposition}[The CM place classes]\label{prop-places-cm-place-classes}
Let $k\subset\Qb$ be a number field and $E=k\cap\Fcm$. Two
archimedean places of $k$ admit a CM comparison if and only if their
restrictions to $E$ are the same archimedean place.
\end{proposition}
\begin{proof}
Let $L/\Q$ be the Galois closure of $k$, put
$G=\Gal(L/\Q)$, $H=\Gal(L/k)$ and
$N=\Gal(L/(L\cap\Fcm))$. The field $\Fcm$ is normal over $\Q$,
so $N$ is normal in $G$, and it is the image of $\Gcm$ in $G$.
Embeddings of $k$ identify with $G/H$. The $N$-orbits on $G/H$
are the fibres of
\[
 G/H\longrightarrow G/NH.
\]
Indeed normality of $N$ makes $NH$ a subgroup, and the orbit of
$gH$ is $gNH/H$. The fixed field of $NH$ is
$k\cap(L\cap\Fcm)=E$, so this map is restriction of embeddings
to $E$.

By the CM part of Theorem~\ref{thm-places-images} and
Proposition~\ref{prop-places-transporter}, the equivalence relation defined
by integral CM comparisons is the relation generated by these
$N$-orbits and by complex conjugation. This is precisely equality
of the restricted archimedean places of $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-places-finite-detection}]
Propositions~\ref{prop-places-cm-compactness} and
\ref{prop-places-cm-place-classes} prove the equivalence of the three
conditions. If $k\subset\Fcm$, every pair of distinct places
therefore has a finite separating diagram. There are finitely many
places. The union of one such diagram for each pair, with their
common objects and labels, is finite and separates them all.

Conversely suppose all distinct places of $k$ are separated, and
set $E=k\cap\Fcm$. Restriction from the places of $k$ to those
of $E$ must be injective. Put $d=[k:E]$. Above a complex place of
$E$ there are exactly $d$ complex places of $k$, so the presence
of one complex place forces $d=1$. If $E$ is totally real, for
each of its real places let $r$ and $s$ be the numbers of real
and complex places of $k$ above it. Then $r+2s=d$, while
injectivity gives $r+s=1$. Hence $d=1$, or $d=2$ and every
place above $E$ is complex. In the latter case $k$ is a CM field,
so $k\subset\Fcm$, contradicting $E\ne k$. Therefore $d=1$
in all cases.
\end{proof}

The finite diagram in the theorem may be assembled into a finite
direct sum of its generators, with its Artin descent maps and
labelled tensors. It is these maps, and their specified integral
lattices, that express the finite test. Forgetting the labels would
be a different assertion about an unmarked cohomology group.

\subsection{A finite Galois-group criterion}

The intersection with $\Fcm$ can be computed from a finite Galois
group and its complex conjugation; no class-field computation is
needed for this step.

\begin{proposition}[The two commutator stages]
\label{prop-places-field-intersection}
Let $L/\Q$ be finite Galois, let $G=\Gal(L/\Q)$, and let
$c_L$ be the restriction of the fixed complex conjugation. Let
$N$ be the normal subgroup generated by
$\{[g,c_L]:g\in G\}$. Then
\begin{equation}\label{eq-places-field-intersections}
 L\cap\Qcm=L^N,\qquad L\cap\Fcm=L^{[N,N]}.
\end{equation}
Consequently $\Fcm$ is the maximal abelian extension of $\Qcm$
inside $\Qb$, and
\[
 \Gcm=\overline{[\Gamma_{\Qcm},\Gamma_{\Qcm}]}.
\]
\end{proposition}
\begin{proof}
Complex conjugation is central on each Galois CM field and hence
on $\Qcm$. Thus $N$ fixes $L\cap\Qcm$. Conversely, the image
of $c_L$ is central in $G/N$. If that image is trivial, $L^N$
is totally real: every embedding is fixed by complex conjugation.
If it is nontrivial, $L^N$ is totally imaginary and quadratic
over its totally real fixed field under this central involution.
It is then a CM field. In either case $L^N\subset\Qcm$, proving
the first equality.

The extension $\Fcm/\Qcm$ is abelian: it is a compositum of the
abelian extensions $K^{\mathrm{ab}}\Qcm/\Qcm$. The image of
$\Gamma_{\Qcm}$ on $L$ is $N$, so the image of its commutator
subgroup is $[N,N]$. It follows that
$L\cap\Fcm\subset L^{[N,N]}$.

For the reverse inclusion put $M=L^N$ and $A=L^{[N,N]}$.
The extension $A/M$ is abelian. If $M$ is CM, take $K=M$;
if $M$ is totally real, take $K=M(i)$. In either case $K$ is
CM and $AK/K$ is abelian, by base change. Hence
$A\subset AK\subset K^{\mathrm{ab}}\subset\Fcm$.
This proves the second equality.

Let $D$ be the closed commutator subgroup of $\Gamma_{\Qcm}$.
In every finite Galois extension $L/\Q$, its image is exactly
$[N,N]$: the image is compact, contains all commutators of the
surjective image $N$, and is generated topologically by them.
The fixed field of $D$ and $\Fcm$ therefore have the same
intersection with every finite Galois $L$. Such fields exhaust
$\Qb$, so they are equal. The fixed field of the closed
commutator of an absolute Galois group is its maximal abelian
extension, which proves the last assertions.
\end{proof}

\begin{corollary}[Finite CM detection from a Galois group]

Let $L$ be the Galois closure of a number field $k$, and define
$N$ from $\Gal(L/\Q)$ and complex conjugation as in
Proposition~\ref{prop-places-field-intersection}. Then a finite CM/Artin
diagram separates all archimedean places of $k$ if and only if
$N$ is abelian.
\end{corollary}
\begin{proof}
Since $\Fcm/\Q$ is normal, $k\subset\Fcm$ is equivalent to
$L\subset\Fcm$. By \eqref{eq-places-field-intersections}, this is
equivalent to $[N,N]=1$. Apply
Theorem~\ref{thm-places-finite-detection}.
\end{proof}

\begin{corollary}[Classical separating families]\label{cor-places-families}
Finite integral CM/Artin diagrams separate all archimedean places of
each of the following number fields:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a totally real field or a CM field;
\item a subfield of a finite abelian extension of a CM field;
\item a subfield of a finite compositum of fields in \textup{(ii)};
\item any cubic field.
\end{enumerate}
In particular this applies to elliptic ring class fields and to
subfields of generalized-dihedral Galois extensions with an
imaginary quadratic fixed field for the abelian subgroup.
\end{corollary}
\begin{proof}
A totally real field $F$ is contained in the CM field $F(i)$.
Every CM field and every abelian extension of one is contained in
$\Fcm$, by definition; the same holds for finite composita and
subfields. For a cubic field, the totally real case is already
covered. Otherwise its Galois closure has group $S_3$, and its
quadratic subfield is imaginary because the discriminant is
negative. The closure is cyclic of degree three over that
imaginary quadratic field, so the cubic field lies in its abelian
closure. Theorem~\ref{thm-places-finite-detection} applies. The last
assertion follows because a ring class field is abelian over its
imaginary quadratic CM field, and the indicated generalized-dihedral
extension is also abelian over that field.
\end{proof}

\section{The abelian lattice criterion}

The CM computation leaves one exact condition for the abelian
diagram: Galois transport must preserve every integer homology
lattice. We prove both necessity and sufficiency, including the
coherence of all the resulting maps.

\begin{proof}[Proof of the abelian assertions in Theorem~\ref{thm-places-images}]
Restrict a comparison to the CM diagram. After possibly composing
with complex conjugation, its Artin action $\sigma$ lies in
$\Gcm$. Lemma~\ref{lem-places-scalar} gives
$\widehat T_A=\rho_A(\sigma)\lambda$ for one common scalar.
Compare on a CM elliptic curve with its canonical integral map
from Proposition~\ref{prop-places-canonical-cm}. Their ratio and its
inverse are integral scalar matrices, so $\lambda=1$ or $-1$.
Both signs preserve every integer lattice. Hence
$\rho_A(\sigma)(\Lambda_A)=\Lambda_{\sigma A}$ for all $A$.

Conversely suppose these lattice equalities hold. Define $T_A$ as
the restriction of $\rho_A(\sigma)$ to $\Lambda_A$. It is an
integral isomorphism. In fact lattice inclusion would suffice:
its integer matrix has determinant a unit at every prime, and
therefore determinant $1$ or $-1$.

For a homomorphism $f:A\to B$, Galois transport satisfies
\[
 \rho_B(\sigma)\widehat f_*=(\widehat{\sigma f})_*\rho_A(\sigma).
\]
The injection of the finite free group of integer linear maps
into its completion restricts this equation to the Betti
lattices. The same reasoning proves product compatibility.
On $H^1$ use $(T_A^{-1})^\vee$, and on $H^r$ take the exterior
power. Their completions agree with Galois transport in every
degree, by its cup-product compatibility.

For an algebraic correspondence, naturality of its etale cycle
class proves the desired equation after completion, hence over
$\Q$ and on the prescribed integer maps. For a rational projector
$p$ the equation $T p=(\sigma p)T$ maps both
$p(V)\cap\Lambda$ and $p(\Lambda)$ to the corresponding target
lattice. All tensor and duality equations hold in the same way.
Use the permutation $e_u\mapsto e_{\sigma u}$ on Artin algebras,
and use $T_{uA}$ on the blocks of a finite-model underlying-$\Q$
scheme. The module maps and \eqref{eq-places-relative-projector} give
descent independent of the finite model. This constructs a
comparison on the entire abelian diagram.

Since $\sigma$ fixes $\Q^{\mathrm{ab}}$, its Tate map is the
identity. Its restriction to CM generators equals the canonical
comparison, because their completions agree. Lemma~\ref{lem-places-kernel}
gives exactly the two lifts differing by $w$. Complex conjugation
supplies the other coset, proving $\Iab=\Sig\sqcup c\Sig$.
\end{proof}

\begin{lemma}\label{lem-places-sigma-subgroup}
The set $\Sig$ is a subgroup of $\Gcm$ normalized by $c$.
\end{lemma}
\begin{proof}
For $\sigma,\tau\in\Sig$, the transport on $A$ for
$\sigma\tau$ is the composite of transport on $A$ for $\tau$
and transport on $\tau A$ for $\sigma$. Both maps preserve
their integer lattices. Applying the same statement to inverse
maps proves closure under inverses. Analytic conjugation is an
integral comparison; conjugating the entire family by it proves
that $c\Sig c^{-1}=\Sig$.
\end{proof}

\subsection{Geometric objects of abelian type}

The lattice criterion also controls many varieties which are not
themselves abelian varieties. Let $\mathcal M^{\mathrm{av}}_{\Qb}$
be the rational tensor category of motives for absolute Hodge
cycles generated by abelian varieties and Artin motives. An
absolute Hodge morphism has rational Betti realizations and
compatible etale realizations at every prime
\citep[Proposition~6.1]{DeligneMilne}. These compatibilities,
rather than a choice of an integral projector, will recover the
geometric lattice.

\begin{proposition}[Extension to abelian type]\label{prop-places-abelian-type}
Enlarge the abelian diagram by all smooth projective varieties
$X/\Qb$ such that $h(X)$ belongs to
$\mathcal M^{\mathrm{av}}_{\Qb}$, using their cohomology lattices
$H^r(X(\C),\Z)/\mathrm{tors}$ and the labelled algebraic maps,
products, dualities and finite-model Artin maps. The Artin image
of this enlarged diagram is still $\Sig\sqcup c\Sig$.
The assertion remains true if absolute Hodge morphisms are
included, with denominators cleared whenever an integral map is
required. In particular, adjoining all K3 surfaces, Fermat
hypersurfaces, and smooth projective unirational varieties of
dimension at most three adds no obstruction to an abelian
comparison.
\end{proposition}
\begin{proof}
Fix $\sigma\in\Sig$ and use its comparison whose completed
action is canonical Galois transport. On tensor constructions
from abelian cohomology and Tate objects this gives rational
Betti maps $T_R$. They commute with every absolute Hodge
morphism: the naturality equation holds after extension to
$\Q_\ell$ by compatibility of absolute Hodge realizations, and
an equality between rational linear maps can be tested after
this extension. The Tate map is the identity because $\sigma$
fixes all roots of unity.

By semisimplicity \citep[Proposition~6.5]{DeligneMilne}, every
object $M$ of $\mathcal M^{\mathrm{av}}_{\Qb}$ is a retract of
a finite direct sum $R$ of these tensor constructions.
Choose morphisms $i:M\to R$ and $p:R\to M$ with $pi=1$, and put
\[
 T_M=(\sigma p)_B\,T_R\,i_B.
\]
Naturality for the idempotent $ip$ shows that this is an
isomorphism. More explicitly, the inverse is
$p_B T_R^{-1}(\sigma i)_B$, and the two products are identities
because $T_R(ip)_B=(\sigma(ip))_B T_R$.
Given another presentation, the absolute Hodge morphism between
the two ambient tensor constructions obtained by composing its
inclusion with $p$ shows that the result is independent of the
presentation. The same argument proves naturality and tensor
compatibility. At every prime $\ell$, the map
$T_M\otimes\Q_\ell$ is the canonical Galois map, by the
compatibility of $i$ and $p$ with etale realization.

Take $M=h^r(X)$ and put
$\Lambda_X^r=H^r(X(\C),\Z)/\mathrm{tors}$. Integral
Betti--etale comparison identifies
$\Lambda_X^r\otimes\Z_\ell$ with the torsion-free etale
cohomology lattice. Canonical Galois transport preserves these
lattices, so
\[
 (T_M\otimes\Q_\ell)
 (\Lambda_X^r\otimes\Z_\ell)
 =\Lambda_{\sigma X}^r\otimes\Z_\ell
 \qquad\text{for every prime }\ell.
\]
A rational number integral at every prime is an integer.
Applying this fact to the matrix of $T_M$ and its inverse in
integer bases gives
$T_M(\Lambda_X^r)=\Lambda_{\sigma X}^r$.
Thus no identification of $\Lambda_X^r$ with a lattice inherited
from the chosen tensor presentation is needed.

All labelled equations hold rationally by the construction and
therefore on the integer lattices. The Artin-block argument of
Section~\ref{sec-places-diagrams} descends these maps to every finite
model. Analytic conjugation gives the same conclusion for
$c\Sig$. The weight sign gives the other abelian comparison;
it acts by $(-1)^r$ on $H^r$ and is unchanged by Tate twists,
whose weights are even. Restriction to the abelian subdiagram
gives the reverse inclusion of Artin images.

The final examples are precisely cases of
\citet[Proposition~6.26]{DeligneMilne}; their Corollary~6.27
also gives the stated absolute Hodge compatibility for products
of these varieties.
\end{proof}

\section{Finite comparisons and integral models}

Every finite collection of the
abelian data admits the following comparison. The map supplied
by this proposition need not be the completed Galois map at
primes or levels that were not prescribed.

\begin{proposition}[Finite abelian comparison]\label{prop-places-finite-comparison}
Fix $\sigma\in\Gcm$, a finite list of abelian varieties over
$\Qb$, finitely many labelled absolute Hodge maps between their
rational tensor constructions, chosen polarizations, and finite
Artin algebra and module data. For every positive integer $N$
there are isomorphisms of the actual integral $H_1$ lattices
which respect the labelled maps, induce the $\sigma$-permutation
on the Artin data, and agree with canonical Galois transport
modulo $N$. Their Tate map is the identity. On any specified
finite list of CM objects they can be required to equal the
canonical CM comparison.
\end{proposition}
\begin{proof}
The comparison is parallel transport of the integral lattice in the canonical model of a Hodge-type Shimura variety: Deligne's connected-component theorem keeps the conjugate point in the same component, and on CM factors the result is the canonical CM map, because $1+3M_r(\Z_3)$ has no nontrivial element of finite order.
Take a product $A$ of the abelian generators, including CM
abelian generators for all specified CM objects, and include
its factor projectors among the labelled tensors. Put
$V=H_1(A(\C),\Q)$, $\Lambda=H_1(A(\C),\Z)$ and
$G=\operatorname{MT}(V)$. Enlarge the list of Hodge tensors to a
finite list cutting out $G$, and include the polarization and
Tate object. The Hodge conjugacy class $X$ gives a Hodge-type
Shimura datum $(G,X)$.

The canonical-model moduli theorem parametrizes these abelian
motives with their indexed absolute Hodge tensors and finite-adic
level structure \citep[Lemma~3.29 and Theorem~3.31,
pp.~45--46]{MilneShimura}. Its reflex field $E$ is contained in
a CM field \citep[proof of Theorem~3.33, p.~46]{MilneShimura}.
Every subfield of a CM field is CM or totally real: pass to a
CM Galois closure, where complex conjugation is central, and
restrict that involution to the subfield. If $E$ is CM then
$E^{\rm ab}\subset\Fcm$. If $E$ is totally real, $E(i)$ is CM
and $E^{\rm ab}E(i)/E(i)$ is abelian, so again
$E^{\rm ab}\subset E(i)^{\rm ab}\subset\Fcm$.

Choose a sufficiently small principal level $N'$ divisible by
$3N$. Deligne's connected-component theorem says that the Galois
action on geometric components of the canonical model factors
through $\Gal(E^{\rm ab}/E)$
\citep[Section~2.6.1 and Theorem~2.6.3, pp.~46--47]{DeligneShimura}.
Hence $\sigma$ sends the point of $A$, with its chosen level,
to a point in the same connected component. In the analytic
moduli description this component carries the integral local
system obtained from the constant lattice $\Lambda$ on a
connected component of $X$ by the appropriate congruence group
\citep[conditions~(2.7.1)--(2.7.3), Proposition~2.8,
Example~2.11 and Theorem~2.12, pp.~23--25]{MilneShimura}.
This is the actual lattice: the finite-adic level specifies its
completion, and intersection with the rational realization
recovers the lattice itself.

Parallel transport along a path between the two points now
gives an integral map $T_A:\Lambda\to\Lambda_{\sigma A}$.
The labelled tensors are flat sections, so this map respects
all of them. The global level structure makes its reduction
modulo $N'$ the canonical $\sigma$-map. On the integral Tate
line it is a unit congruent to $1$ modulo $3$, hence the unit
$1$. The factor projectors yield the separate maps for the
original varieties.

On a CM factor $B$ the image of $G$ is a torus, so its Hodge
homomorphism is constant on the connected conjugacy class.
Thus $T_B$ is a Hodge isometry. The canonical CM map $\alpha_B$
is another integral Hodge isometry with the same action modulo
$N'$. Their quotient belongs to the finite group of isometries
of the positive definite form obtained from the polarization
and Weil operator, and is the identity modulo $3$.
The group $1+3M_r(\Z_3)$ has no nontrivial finite-order element:
if $U=1+3^sW$ with $s\ge1$ and $W\not\equiv0\pmod3$, a
prime-order power is excluded by expansion modulo $3^{s+1}$
for primes other than $3$, while
\[
 U^3=1+3^{s+1}\bigl(W+3^sW^2+3^{2s-1}W^3\bigr)
\]
raises the valuation exactly once. Therefore $T_B=\alpha_B$.
Tensor operations and projectors give equality on the specified
CM motives.

Finally take all finitely many conjugate blocks needed to
express the given finite-model data in the same product $A$.
The Artin permutation $e_u\mapsto e_{\sigma u}$, together with
these block maps, respects the algebra and module maps of
Section~\ref{sec-places-diagrams}. This proves the assertion with its
finite Artin labels. No Hodge-filtration preservation is claimed
on a non-CM factor.
\end{proof}

\section{Quartic fields and excluded Galois extensions}
\label{sec-places-quartic}

The finite group criterion explains why a quartic of signature
$(2,1)$ is the first obstruction to separation by CM motives.

\begin{proposition}[The quartic classification for CM tests]
\label{prop-places-quartic-classification}
The CM/Artin diagram separates all archimedean places of a quartic
number field, by a finite diagram, except when its Galois closure
has group $S_4$ and its signature is $(2,1)$. In that exceptional
case the field intersects $\Fcm$ in $\Q$, and all three of its
archimedean places have isomorphic CM/Artin diagrams.
\end{proposition}
\begin{proof}
The transitive subgroups of $S_4$ are $C_4,V_4,D_8,A_4,S_4$.
For completeness, intersect such a subgroup $G$ with the normal
Klein four group in $S_4$. The order of $G$ is divisible by four. The
quotient embeds in $S_3$. An intersection of order one is
incompatible with these orders; an intersection of order two
leaves only a cyclic group of order four, since the unique
index-two subgroup of $S_4$ is $A_4$. An intersection of order
four gives orders $4,8,12,24$, with the displayed groups.

In the abelian cases the subgroup $N$ of
Proposition~\ref{prop-places-field-intersection} is trivial. In $D_8$
it lies in the commutator subgroup of order two; in $A_4$ it
lies in $V_4$. These are abelian. For $S_4$, conjugation is
the identity in the totally real case. In signature $(0,2)$
it is a double transposition, so $N\subset V_4$ and is again
abelian.

In signature $(2,1)$, complex conjugation is a transposition.
Its commutators with conjugate transpositions include a
three-cycle. They are even, and their normal closure is
$A_4$. Thus $N=A_4$ and $[N,N]=V_4$. The latter acts
transitively on the four embeddings of the quartic. Therefore
the fixed subfield $k\cap L^{V_4}$ is $\Q$.
Proposition~\ref{prop-places-field-intersection} and
Theorem~\ref{thm-places-finite-detection} prove all assertions.
\end{proof}

For $f(X)=X^4-X-1$, the discriminant is $-283$. Modulo $2$
the polynomial is irreducible: it has no linear factor and is
not divisible by $X^2+X+1$, the only irreducible quadratic.
Modulo $7$ it is
\[
 (X-3)(X^3+3X^2+2X-2),
\]
and the cubic has no root in $\mathbf F_7$. The Galois group
therefore contains a four-cycle and a three-cycle and is $S_4$.
The derivative $4X^3-1$ has one real zero, the value at that
minimum is negative, and the polynomial tends to $+\infty$ at
both ends. It has exactly two real roots, one in $(-1,0)$ and
one in $(1,2)$. This also verifies the signature $(2,1)$.
The classical arithmetic of this example is discussed by
\citet[Notes~5.4, p.~438]{SerreJordan}.

Let $L$ be its splitting field. Label the real roots $1,2$
and the nonreal conjugate roots $3,4$, so that $c_L=(34)$.
The preceding proof gives
\begin{equation}\label{eq-places-quartic-fields}
 L\cap\Qcm=L^{A_4}=\Q(\sqrt{-283}),\qquad
 L\cap\Fcm=L^{V_4}.
\end{equation}
The second equality can also be read directly: the fixed field
$L^{V_4}$ is cyclic of degree three over the imaginary quadratic
field, while the commutator subgroup of $A_4$ is $V_4$.
Hence $\Gcm$ maps onto $V_4$. Its element $(12)(34)$ exchanges
the real roots. Proposition~\ref{prop-places-canonical-cm} supplies
an integral comparison of their entire CM/Artin diagrams.
The other double transpositions move a real root to a nonreal
one, giving the assertion about all three places.

\subsection{The single elliptic obstruction}

We establish the local image used to measure the size of
$\Sig$. Fix an integral Betti basis of
\[
 E/\Q:\qquad y^2=x(x-1)(x-3).
\]
Its completion is the basis of its Tate modules used below.

\begin{lemma}\label{lem-places-elliptic-image}
For this elliptic curve,
\[
 \rho_{E,5}(\Gamma_\Q)=\GL_2(\Z_5),\qquad
 \rho_{E,5}(\Gcm)=\SL_2(\Z_5).
\]
\end{lemma}
\begin{proof}
At $3$ the displayed equation has $c_4=112$ and
$\Delta=576$, with $v_3(\Delta)=2$. It is minimal and has
multiplicative reduction, which is split over an unramified
quadratic extension. Tate uniformization there has a parameter
$q$ with $v_3(q)=2$, because
$j(q)=q^{-1}+744+\cdots$ and $v_3(j(E))=-2$
\citep[Section~19, pp.~43--44]{ConradTate}.
Its $5^n$-torsion is represented by $\zeta_{5^n}$ and
$q^{1/5^n}$. Over the maximal unramified extension, all
prime-to-$3$ roots of unity and all $5^n$th roots of units
are available. The Kummer character of $q$ is therefore twice
the tame $5$-adic character of a uniformizer. Since two is
a $5$-adic unit, inertia contains a full unipotent subgroup
\[
 U(\Z_5),\qquad U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},
\]
in a suitable integral Tate basis.

At $7$ direct substitution gives
$E(\mathbf F_7)=\{O,(0,0),(1,0),(3,0)\}$. Its Frobenius
polynomial is $T^2-4T+7$, whose discriminant is a nonsquare
modulo five. Thus the mod-$5$ representation is irreducible.
Some element of the image carries the primitive fixed vector
of $U$ to a vector independent modulo five. In the basis
given by these two vectors, the original and conjugate
unipotent groups are the full upper and lower root groups;
their parameters have merely been multiplied by units.

These groups generate $\SL_2(\Z_5)$. Elementary row
operations clear an invertible first-column entry and then
the second off-diagonal entry; diagonal matrices follow from
\[
 U(u)\begin{pmatrix}1&0\\-u^{-1}&1\end{pmatrix}U(u)
     =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
 \quad(u\in\Z_5^\times).
\]
The determinant is the surjective cyclotomic character,
proving the first image equality. This is the root-group
argument appearing in \citet[pp.~265--266]{ConradWong},
with the valuation-two input verified above.

Put $N_0=\Gamma_{\Qcm}$. Complex conjugation is central on
$\Qcm$, so $[\gamma,c]\in N_0$ for every
$\gamma\in\Gamma_\Q$. On $T_5E$, conjugation is an
involution of determinant $-1$. The projectors $(1+c)/2$
and $(1-c)/2$ give a basis in which it is
$D_c=\operatorname{diag}(1,-1)$. The first image equality
supplies every $U(t)$, and
$[U(t),D_c]=U(2t)$. Normality of $N_0$ then supplies the
lower root group as well. Thus its image contains
$\SL_2(\Z_5)$.

The closed commutator of $N_0$ lies in $\Gcm$, since
$\Fcm/\Qcm$ is abelian. The group $\SL_2(\Z_5)$ is
perfect: for $D=\operatorname{diag}(2,1/2)$,
$[D,U(t)]=U(3t)$, and three is a unit. Hence every upper
root element is a commutator, and likewise every lower one.
The image of a closed commutator under a continuous
surjection of compact groups is the closed commutator of
the image. It follows that $\rho_{E,5}(\Gcm)$ contains
$\SL_2(\Z_5)$. Its determinant is one, because
$\Q^{\mathrm{ab}}\subset\Fcm$, proving the second equality.
\end{proof}

\begin{proposition}[Size of the abelian candidate subgroup]
\label{prop-places-thinness}
The subgroup $\Sig$ is Borel, Haar-null and meagre in
$\Gcm$. For every nonempty clopen subset $C\subset\Gcm$,
the set $\Sig\cap C$ is null and meagre in $C$.
\end{proposition}
\begin{proof}
There are only countably many abelian varieties over $\Qb$
given by finite algebraic data. Choosing representatives of
their isomorphism classes suffices, because algebraic
isomorphisms act integrally on homology and the Galois
transport square is natural. For each chosen $A$, choose
a finite field of definition $K$ and integer bases for
$\Lambda_{uA}$ for its finitely many embeddings $u$.
On each clopen set specifying $\sigma|_K$, the completed
transport is a continuous map between two fixed completed
lattices. Preservation of the integer lattices means that
its matrix belongs to the countable set $\GL_{2\dim A}(\Z)$
inside $\GL_{2\dim A}(\Zhat)$. Each prescribed matrix has
closed inverse image. The condition for $A$ is therefore
a countable union of closed sets. The intersection over
all $A$ is Borel. The subgroup property is
Lemma~\ref{lem-places-sigma-subgroup}.

For the fixed rational elliptic curve of
Lemma~\ref{lem-places-elliptic-image}, membership in $\Sig$ forces
\[
 \rho_{E,5}(\sigma)\in\SL_2(\Z)\subset\SL_2(\Z_5).
\]
The determinant is one because $\sigma$ fixes all roots of
unity. This uses the completion of the chosen Betti basis;
it does not replace a profinite basis by an arbitrary one.
The set on the right is countable. Normalized Haar measure
on $\Gcm$ pushes forward to normalized Haar measure on
$\SL_2(\Z_5)$ by the surjection in
Lemma~\ref{lem-places-elliptic-image}. Every singleton in this
infinite compact group has measure zero. Consequently
each prescribed-matrix fibre is Haar-null.

Each fibre is also closed with empty interior. Otherwise
the kernel of the surjection would contain an open subset
and hence be open. Its compact quotient would then be
discrete and finite, contrary to the infinite quotient
$\SL_2(\Z_5)$. Thus the union of these countably many
fibres is meagre, and contains $\Sig$. The Borel subgroup
is therefore null and meagre. A nonempty clopen subset
has positive Haar measure, and restriction of these
closed nowhere-dense fibres to it is still nowhere dense.
This proves the relative assertion.
\end{proof}

The quartic root-exchange condition is a nonempty clopen
cylinder in $\Gcm$, by \eqref{eq-places-quartic-fields}. The last
proposition applies to it. A more explicit excluded
extension may be prescribed. The joint image of $\Gcm$
in $V_4\times\SL_2(\Z_5)$ is the full product: a proper
subdirect product would, by the elementary quotient
construction for a subdirect product, give a common
nontrivial quotient of the abelian group $V_4$ and the
perfect group $\SL_2(\Z_5)$. No such quotient exists.
Thus one may simultaneously prescribe $(12)(34)$ and
\[
 U(a),\qquad a=\sum_{n\ge1}5^{n!}\in\Z_5\setminus\Q.
\]
To verify irrationality, its partial sum $a_N$ satisfies
$v_5(a-a_N)=(N+1)!$. An equality $a=r/s$, with $5\nmid s$,
would make the nonzero integer $r-sa_N$ divisible by
$5^{(N+1)!}$ while its ordinary absolute value is at most
$C5^{N!}$ for all sufficiently large $N$, a contradiction.
Such an extension fails the integer-lattice condition on $E$.
This excludes that extension, not every extension of the
root exchange.

\section{A comparison through abelian threefolds}\label{sec-places-lowdim}
This section proves Theorem~\ref{thm-places-lowdim}. The issue is to choose one Galois element for an infinite collection of integral lattices. We first prove an arithmetic openness statement for each finite family and then a relative approximation statement which fixes every previously chosen matrix.

\subsection{The finite derived groups}
All Tate modules in this section are covariant homology Tate modules. Thus their integral comparison with $\Lambda_A$ uses the same torsion points as $\rho_A$; cohomology is obtained by inverse duality. A finite model extension defines every endomorphism and every finite list of absolute Hodge tensors under discussion.

\begin{lemma}[Low-dimensional groups and their joint kernels]\label{lem-places-lowdim-groups}
Let $A_1,\ldots,A_n$ be geometrically simple non-CM abelian varieties over $\Qb$ of dimension at most three. Put $V_i=H_1(A_i(\C),\Q)$, $M_n=\MT(\bigoplus_{i\le n}V_i)$ and $H_n=M_n^{\mathrm{der}}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_n$ is semisimple and simply connected; each of its $\Q$-simple factors has noncompact real points;
\item the Mumford--Tate conjecture holds for the finite product $\prod_{i\le n}A_i$;
\item the forgetting map $p_n:H_n\to H_{n-1}$ has a connected simply connected semisimple kernel $L_n$, and there is a $\Q$-decomposition
\[
 H_n=L_n\times C_n,
 \qquad p_n|_{C_n}:C_n\xrightarrow{\sim}H_{n-1}.
\]
Every nontrivial $\Q$-simple factor of $L_n$ has noncompact real points. We allow $H_0=L_0=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The known classification gives the following derived groups in their actions on $V=H_1(A(\C),\Q)$. Here $g=\dim A$, $\psi$ is a polarization, and the quaternion algebra is indefinite.
\[
\begin{array}{c|c|c}
 \End^0(A)&\text{dimension and coefficient space}&\MT(A)^{\mathrm{der}}\\ \hline
 \Q&1\le g\le3&\Sp(V,\psi)\\
 F\text{ totally real}&[F:\Q]=g\in\{2,3\},\ \dim_FV=2
     &\Res_{F/\Q}\SL_F(V)\\
 B\text{ quaternion division}&g=2,\ \dim_BV=1
     &\SL_1(B^{\mathrm{op}})\\
 E\text{ imaginary quadratic}&g=3,\ \dim_EV=3
     &\SU_E(V,h).
\end{array}
\]
In the last row the Hermitian signature is $(2,1)$, up to interchange. The remaining simple cases are of CM type and are excluded by hypothesis. These are the low-dimensional Hodge groups of Moonen and Zarhin \citep[\S\S2.1--2.3 and Proposition~2.4, author pp.~8--9; Theorem~2.7, p.~10]{GenMoonenZarhin1999}. Their Hodge group in the last row is the full unitary group, whose derived group is the displayed special unitary group.

The coefficient forms specify the actions, not just their isogeny types. For real multiplication, Rosati is the identity on $F$, and the trace pairing defines a unique alternating $F$-form $\Psi$ by $\Tr_{F/\Q}(a\Psi(v,w))=\psi(av,w)$. It is nondegenerate and $F$-bilinear. For an imaginary quadratic coefficient field, choosing $a\in E^\times$ with $\bar a=-a$ expresses $\psi=\Tr_{E/\Q}(ah)$ for a Hermitian form $h$. For quaternion multiplication, $V$ is a rank-one left $B$-module; its commuting algebra acts on the right and is $B^{\mathrm{op}}$. These descriptions explain the groups in the table. Each is simply connected. Their real groups are respectively $\Sp_{2g}(\R)$, $\SL_2(\R)^g$, $\SL_2(\R)$ and $\SU(2,1)$, and are noncompact.

The factor Mumford--Tate theorems are the elliptic theorem of Serre and the prime-dimensional theorem of Tankeev and Ribet, in the precise formulations of Lombardo \citep[Theorems~2.17--2.18, p.~1225]{GenLombardoNonsimple2015}. The prime-dimensional theorem covers absolutely simple varieties of dimensions two and three, including their possible endomorphism algebras. Commelin's theorem then gives the Mumford--Tate conjecture for the finite product \citep[Theorem~10.5, p.~676]{GenCommelin2019}. No independence of its separate factor groups is inferred from that theorem.

Write $H_i^{(1)}=\MT(V_i)^{\mathrm{der}}$. The projections $H_n\to H_i^{(1)}$ are surjective, and the sum representation embeds $H_n$ into their product. We verify simple connectedness of this subdirect product. Over $\Qb$, write its simply connected cover as $\prod_jS_j$. For an absolutely simple factor $T$ of one target $H_i^{(1)}$, the images of the $S_j$ are commuting connected normal subgroups of $T$. Exactly one has nontrivial image, and that map is a central isogeny onto $T$. Since $T$ is simply connected, the map is an isomorphism. Every $S_j$ reaches some target, since otherwise the faithful product representation would kill its positive-dimensional image. Consequently the kernel of $\prod_jS_j\to H_n$ has trivial coordinate in every $S_j$. It is trivial. Simple connectedness descends to $\Q$.

A $\Q$-simple factor $S$ of $H_n$ reaches a $\Q$-simple target factor. Its connected normal image is the full target, and its kernel is finite by $\Q$-simplicity. The target is simply connected, so the map is an isomorphism. Thus every such $S$ has the real noncompactness and one of the forms just listed.

Apply the same argument to $p_n$. Over $\Qb$, each target simple factor is the isomorphic image of exactly one source factor; the other source factors form the kernel. The kernel subset and its complementary subset are stable under Galois. The corresponding factors therefore descend and give the stated decomposition and rational section $j_n:H_{n-1}\to H_n$. This also proves all assertions about $L_n$.
\end{proof}

\subsection{Integral classical groups}
We need a lifting fact to pass from finite simple groups to full compact integral groups. The proof also makes the exclusion of finitely many small primes explicit.

\begin{lemma}[Congruence lifting at good primes]\label{lem-places-classical-lifting}
Let $\ell\ge7$. Let $J(\mathcal O)$ be one of $\SL_2(\mathcal O)$ for a finite unramified extension $\mathcal O/\Z_\ell$, $\SL_3(\Z_\ell)$, $\Sp_{2g}(\Z_\ell)$ for $g\le3$, or the special unitary group of a unimodular three-dimensional Hermitian form for the unramified quadratic extension of $\Z_\ell$. A closed subgroup with full reduction modulo $\ell$ is the whole group. These groups are topologically perfect, and their finite reductions are perfect with simple quotient by their center.
\end{lemma}
\begin{proof}
The finite assertions are classical; for the lifting assertion we start from lifts of integral transvections and fill the congruence layers of the subgroup one at a time.
The finite assertions are the classical perfectness and projective simplicity theorems \citep[Theorems~4.4--4.5, pp.~22--23; Theorems~8.7--8.8, pp.~72--74; Lemmas~10.13--10.14 and Theorem~10.15 with its proof, pp.~122--123]{GenTaylorClassical2021}. The assumption $\ell\ge7$ excludes all their small-field exceptions. We prove the lifting assertion.

Suppose $R$ is a closed subgroup with full reduction. If $u=1+N$ is an integral transvection with $N^2=0$, choose $g\in R$ reducing to $u$, and write $g=u(1+\ell B)$ modulo $\ell^2$. Expansion gives
\[
 g^\ell\equiv u^\ell
 \left(1+\ell\sum_{j=0}^{\ell-1}\operatorname{Ad}(u^{-j})B\right)
          \pmod{\ell^2}.
\]
The summand is
$B+j(BN-NB)-j^2NBN$. The sums of $1,j,j^2$ vanish modulo $\ell$, since their integer formulas have denominators dividing $6$. Hence
\begin{equation}\label{eq-places-first-layer}
               g^\ell\equiv1+\ell N\pmod{\ell^2}.
\end{equation}
The image of $R\cap\ker(J(\mathcal O)\to J(\mathcal O/\ell))$ in the first congruence layer is an $\mathbf F_\ell$-subspace invariant under the finite group.

For $\SL_2(\mathcal O)$, use all transvections $1+aE_{12}$ and their lower versions, with $a$ in the residue field. Their conjugates span $\mathfrak{sl}_2(\mathcal O/\ell)$ over $\mathbf F_\ell$: upper and lower root matrices give the off-diagonal entries, and conjugation supplies every trace-zero diagonal matrix. For $\SL_3$, the root matrices $E_{ij}$ and their conjugates similarly span all trace-zero matrices. Thus the first layer is full in these cases.

For $\Sp_{2g}$ with alternating matrix $J_0$, the transvection logarithms are $vv^tJ_0$. The map sending a symmetric matrix $B$ to $BJ_0$ identifies symmetric matrices with the symplectic Lie algebra. Rank-one matrices $vv^t$ span the symmetric matrices: use $e_i e_i^t$ and $(e_i+e_j)(e_i+e_j)^t-e_ie_i^t-e_je_j^t$. Equation~\eqref{eq-places-first-layer} therefore gives the entire first layer.

For the unitary case, every unimodular rank-three Hermitian form over the unramified ring has a hyperbolic plane and a unit line. Rescaling gives the matrix
\[
 J_0=\begin{pmatrix}0&0&1\\0&1&0\\1&0&0\end{pmatrix}.
\]
Choose a trace-zero unit $\theta$ in the quadratic ring, with $\theta^2=d\in\Z_\ell^\times$. Put $a=x+y\theta$ and $b=-a\bar a/2+z\theta$. Then
\[
 Q(x,y,z)=
 \begin{pmatrix}1&-\bar a&b\\0&1&a\\0&0&1\end{pmatrix},
 \qquad
 Q^{-1}=\begin{pmatrix}1&\bar a&\bar b\\0&1&-a\\0&0&1\end{pmatrix}.
\]
Direct multiplication gives $\bar Q^tJ_0Q=J_0$ and $\det Q=1$. The transvection $1+\theta E_{13}$ gives a nonzero vector in the first layer by \eqref{eq-places-first-layer}.

Let $W$ be that layer. The entries of $Q BQ^{-1}$, for a matrix $B$, are polynomials of total degree at most four in $x,y,z$. Since $\ell\ge7$, interpolation over $\mathbf F_\ell$ recovers every coefficient from the values of these polynomials. Invariance of $W$ under the upper and lower unitary root groups therefore makes $W$ stable under brackets with the six derivatives at the identity. The three upper derivatives are
\[
 P_x=-E_{12}+E_{23},\qquad
 P_y=\theta(E_{12}+E_{23}),\qquad P_z=\theta E_{13};
\]
the lower derivatives are $M_t=J_0P_tJ_0$. In addition,
\[
 [P_x,M_x]=\operatorname{diag}(-1,0,1),\qquad
 [P_x,M_y]=\theta\operatorname{diag}(-1,2,-1).
\]
These eight matrices form a basis of the special unitary Lie algebra. For example, separate the coefficients of $1,\theta$ in their nine entries; the resulting $18$ by $8$ coefficient matrix has an $8$ by $8$ minor equal to $-1$. Thus $W$ is a nonzero ideal of that Lie algebra. After extending the residue field quadratically the algebra is $\mathfrak{sl}_3$, which is simple in characteristic greater than three; faithful scalar extension shows that the original ideal is the full algebra. This proves fullness of the first unitary layer.

In every case,
\[
 (1+\ell^mX)^\ell\equiv1+\ell^{m+1}X
                    \pmod{\ell^{m+2}}\qquad(m\ge1)
\]
gives every subsequent congruence layer. Successive approximation and closedness imply that $R$ contains the first congruence subgroup, and full reduction then gives $R=J(\mathcal O)$. Finally, apply this lifting conclusion to the closure of the commutator subgroup: its finite reduction is the whole perfect finite group. The compact group is therefore topologically perfect.
\end{proof}

\subsection{Openness after fixing all CM abelian extensions}
We now use arithmetic images, keeping the joint group of a finite family throughout.

\begin{lemma}[Derived arithmetic openness]\label{lem-places-derived-open}
Let $A$ be a finite product of the non-CM simple varieties in Lemma~\ref{lem-places-lowdim-groups}, and let $H=\MT(H_1(A,\Q))^{\mathrm{der}}$. For a sufficiently large finite Galois field $K/\Q$ defining the data, the image
\[
 \rho_A(\Gamma_K\cap\Gcm)
\]
contains a compact open subgroup of $H(\Af)$. The assertion remains true after any further finite extension of $K$.
\end{lemma}
\begin{proof}
First enlarge the finite family to its finite $\Gamma_\Q$-orbit of geometric isogeny classes. Choose representatives, polarizations and isogenies for the action of complex conjugation. We will project back to the original family at the end. Lemma~\ref{lem-places-lowdim-groups} applies to this enlarged family and its joint groups $M,H$.

Choose a number field $k$ defining the data and making every algebraic $\ell$-adic monodromy group connected. The common finite connectedness extension is the one recalled in \citet[\S1.1]{CadoretMoonen}. The Mumford--Tate equality in Lemma~\ref{lem-places-lowdim-groups} allows their integral theorem to be applied: each local image is open in $M(\Q_\ell)$, and at all but finitely many primes it contains
$[M(\Z_\ell),M(\Z_\ell)]$ \citep[Theorem~A(i), author p.~2, and \S\S1.1--1.3]{CadoretMoonen}. The integral models here are the closures in the Betti lattice; outside finitely many primes they are smooth reductive models.

Serre's almost-independence theorem for the full family of Tate modules of the one abelian variety $A$ gives a finite extension $k'/k$ with
\begin{equation}\label{eq-places-prime-product}
       \rho_A(\Gamma_{k'})=\prod_\ell\rho_{A,\ell}(\Gamma_{k'}).
\end{equation}
This is independence in its product sense, not independence of separate abelian factors \citep[\S1, p.~542; Theorem~1 and \S3.1, p.~544]{GenSerreIndependence2013}. Reapply the integral theorem over $k'$. Take $K/\Q$ finite Galois containing $k'$ and all the chosen model and isogeny data. The image of $\Gamma_K$ is a compact finite-index subgroup of \eqref{eq-places-prime-product}, hence is open in that product. It contains independent local neighborhoods, equal to the full local image at all but finitely many primes.

At a good prime, $H(\Z_\ell)$ is a product of the groups in Lemma~\ref{lem-places-classical-lifting}; quaternion algebras split there, real coefficient fields are unramified, and the imaginary quadratic unitary form is split or unramified unitary. Its topological perfectness puts it inside the closed arithmetic image containing $[M(\Z_\ell),M(\Z_\ell)]$. At each of the remaining primes intersect a local open arithmetic subgroup with $H(\Q_\ell)$. Consequently
\begin{equation}\label{eq-places-supported-open}
 W\subset\rho_A(\Gamma_K),\qquad
 W\subset H(\Af)\text{ compact open},\qquad
 W_\ell=H(\Z_\ell)\text{ for almost all }\ell.
\end{equation}
In particular, an element supported at one prime and one local simple factor of $W$ has a Galois preimage. This support assertion is why \eqref{eq-places-prime-product} is needed.

Let $c$ permute the chosen varieties by $i\mapsto\pi(i)$, and choose isogenies $\phi_i:cA_i\to A_{\pi(i)}$. Let $c_i$ be the anti-complex-linear Betti map, and put $C_i=(\phi_i)_*c_i$. These maps combine into a rational map $C$ on the sum representation. Naturality of Betti--\'etale comparison gives the conjugation automorphism
\[
 \theta:\rho_A(\gamma)\longmapsto\rho_A(c\gamma c)
                  \qquad(\gamma\in\Gamma_K).
\]
It is induced on $M$ by $C$ or $C^{-1}$; these have the same conjugation action because $C^2$ is a geometric endomorphism and centralizes $M$. Thus $\theta^2=1$, $\theta$ preserves $H$, and on the Hodge homomorphism one has $C h(z) C^{-1}=h(\bar z)$.

On any $\theta$-fixed $\Q$-simple factor $S$ of $H$, the automorphism $\theta$ is nontrivial. Otherwise the projection $h_{S^{\mathrm{ad}}}$ would satisfy $h_{S^{\mathrm{ad}}}(z)=h_{S^{\mathrm{ad}}}(\bar z)$. On the unit circle this makes its image have exponent two, hence be trivial by connectedness; on positive real scalars the weight is central, so the adjoint image is also trivial. This contradicts the definition of the Mumford--Tate group as the smallest rational algebraic group containing the Hodge homomorphism.

Write such a factor as a restriction of scalars from its centroid field. If $\theta$ acts nontrivially on that field, it either exchanges local factors or acts nontrivially on the centroid of a fixed local Lie algebra. If it fixes the field, its nontrivial algebraic automorphism stays nontrivial after every faithful completion. Outside finitely many primes these statements also hold after reduction: choose a nonzero difference of coefficients witnessing the automorphism and exclude the primes dividing its norm and its denominators. Thus every fixed local simple factor has a nontrivial Lie automorphism, with nontrivial reduction at all but finitely many primes.

Set
\[
 U_0=\Gamma_K\cap\Gamma_{\Qcm},\qquad N=\rho_A(U_0).
\]
The group $N$ is closed and normal in $\rho_A(\Gamma_K)$. Since $c$ is central on $\Qcm$, for each $\gamma\in\Gamma_K$ one has
\begin{equation}
 [\gamma,c]\in U_0,
 \qquad g\theta(g)^{-1}\in N\quad(g=\rho_A(\gamma)).
\end{equation}
We show that $N$ contains a compact open subgroup of $H(\Af)$, using only supported elements from \eqref{eq-places-supported-open}.

At a good fixed local simple factor $J$, some reduction of $g\theta(g)^{-1}$ is noncentral. Indeed, if every such element were central, the resulting map into the center would be a homomorphism from the perfect finite group. It would be trivial, so $\theta$ would fix every finite-group element. For the linear and symplectic groups, root transvections span the Lie algebra; for the unitary group, the polynomial families and interpolation in Lemma~\ref{lem-places-classical-lifting} give the same conclusion. The reduced Lie automorphism would be the identity, a contradiction. Projective simplicity and perfectness therefore make the reduction of the normal subgroup $N\cap J$ the whole group: a noncentral normal subgroup surjects onto the simple projective quotient, and the remaining quotient of the perfect group is central abelian. Lemma~\ref{lem-places-classical-lifting} gives the full integral factor inside $N$.

If $\theta$ exchanges two local simple factors, choose $g$ supported on the first. The element $g\theta(g)^{-1}$ has support on that pair. Its commutator with an element supported on the first has support on the first alone and is the corresponding commutator there. Perfectness gives the full good integral factor; applying $\theta$ gives the other. This deals also with exchanged rational factors.

At an exceptional prime, let $J$ be a fixed local simple factor, let $U\subset J(\Q_\ell)$ be a sufficiently small supported open subgroup from $W$, and put $R=N\cap J(\Q_\ell)$. For $X\in\Lie J$, the convergent exponential gives a curve
\[
 \exp(tX)\theta(\exp(tX))^{-1}\in R
\]
on a small $\ell$-adic ball, with derivative $X-\theta X$. The derivatives of its conjugates by $U$ span a nonzero subspace stable under $\operatorname{Ad}U$. Differentiating this invariance makes it an ideal of the $\Q_\ell$-simple Lie algebra, so it is the whole Lie algebra. Select finitely many curves with basis derivatives. Their product has invertible derivative at zero. In coordinates it is $J_0x+P(x)$, with $P$ of order at least two. Shrinking the ball makes $J_0^{-1}P$ strictly contracting; iteration of $x\mapsto y-J_0^{-1}P(x)$ gives a solution for every sufficiently small $y$. Thus the product image contains an open neighborhood of the identity lying in $R$.

For an exchanged exceptional pair, the supported second commutators have derivatives $(\operatorname{Ad}_u-1)X$ in one factor. Their span is the entire semisimple Lie algebra: a functional annihilating all of them annihilates every bracket by differentiating in $u$, and hence vanishes. The same contraction argument applies. It also proves that the closed commutator subgroup of any open subgroup of a local semisimple group is open.

We have obtained independently supported open subgroups at the exceptional primes and full integral factors elsewhere. Their finite supported products lie in $N$, and closedness includes their entire compact product. Finally,
\[
 \overline{[U_0,U_0]}\subset\Gamma_K\cap\Gcm,
 \qquad
 \rho_A\bigl(\overline{[U_0,U_0]}\bigr)
                       =\overline{[N,N]}.
\]
For the inclusion, $K_0^{\mathrm{ab}}\Qcm/\Qcm$ is abelian for every CM field $K_0$, so the derived subgroup of $\Gamma_{\Qcm}$ fixes their compositum $\Fcm$. The equality follows from compactness and surjectivity onto $N$. Good local factors are topologically perfect; at the remaining primes their open commutator subgroups are open by the preceding paragraph. Supported products therefore put a compact open subgroup of $H(\Af)$ inside $\rho_A(\Gamma_K\cap\Gcm)$.

Projection back to the original finite family preserves this conclusion. Its map on derived groups is a projection from a rational direct product by Lemma~\ref{lem-places-lowdim-groups}; the rational section carries integral models into one another outside finitely many primes, so the projection is open on finite adeles. Finally a further finite extension has finite-index compact image and hence still contains an open subgroup of the former compact open subgroup. This proves the last assertion.
\end{proof}

\subsection{A finite CM quotient and relative approximation}
The next argument supplies the rational comparison point in exactly the finite category where approximation is used.

\begin{lemma}[A comparison fixing the CM quotient]\label{lem-places-cm-quotient}
For a finite family as in Lemma~\ref{lem-places-lowdim-groups} and $\sigma\in\Gcm$, there is a rational tensor comparison $T_0$ between the family and its $\sigma$-conjugate, with Tate map $1$, for which
\[
             a=T_0^{-1}\rho(\sigma)\in H_n(\Af).
\]
The comparison can be chosen integral on the finitely many abelian generators.
\end{lemma}
\begin{proof}
Choose a finite set of rational Hodge tensors cutting out $M_n$ in its faithful sum representation, including polarizations and factor projectors. Let $N$ be a faithful rational representation of $M_n^{\mathrm{ab}}$. As an object of the category generated by the sum motive, it is an abelian CM motive: this is the construction in the proof of Commelin's Lemma~4.18, using his Lemma~3.8, Theorem~4.13 and \S4.16 \citep[pp.~655, 657--659]{GenCommelin2019}. In concrete terms, $N$ has a finite presentation by sums, tensors, duals and projectors of CM abelian motives. The Hodge realization is fully faithful over $\Qb$ \citep[Theorem~6.25, corrected version p.~64]{DeligneMilne}, so the identification of this presentation with the representation inside the original tensor category is an absolute-Hodge isomorphism. It is defined over a finite extension.

Adjoin those finitely many CM generators, their projectors and their identification maps to the finite comparison data. Proposition~\ref{prop-places-finite-comparison} gives an integral comparison $T_0$ on the generators which equals canonical CM transport on these CM objects and has Tate map $1$. Canonical CM transport respects absolute Hodge maps as well as algebraic correspondences: its completion is Galois transport, which respects the $\ell$-adic realizations of absolute Hodge maps; injectivity of rational realization into its completion then gives the rational equality. Hence the induced map on $N$ is its canonical CM map.

Both $T_0$ and $\rho(\sigma)$ respect the chosen tensors, so their quotient lies in $M_n(\Af)$. They induce the same map on the faithful representation $N$ of $M_n^{\mathrm{ab}}$. Their quotient therefore lies in the kernel $\ker(M_n\to M_n^{\mathrm{ab}})=H_n$, as asserted. This uses a finite CM presentation; it assumes no rational lifting theorem for an infinite motivic group.
\end{proof}

The form of strong approximation used below is the following classical theorem: for a semisimple simply connected group over $\Q$ whose nontrivial $\Q$-simple factors have noncompact real points, the rational points are dense in its finite adelic points. Kneser's product and restriction-of-scalars lemmas reduce to the simple factors \citep[Hilfss\"atze~2.3 and~2.5, pp.~193--194]{GenKneser1965}. The required sufficiency is Platonov's Theorem~A \citep[p.~1140]{GenPlatonov1969}, with the addendum \citep[\S\S1--2, pp.~784--785]{GenPlatonov1970}. See also the precise formulation in \citet[Theorem~2.3 and preceding reduction, pp.~11--12]{RapinchukStrong}. We apply it to the kernel $L_n$, never to a torus quotient.

\begin{lemma}[Integral approximation fixing earlier matrices]\label{lem-places-relative-integrality}
Fix the first $n$ simple varieties, $\sigma\in\Gcm$, and their conjugate targets. Suppose that on the first $n-1$ generators the completed maps $\rho_i(\sigma)$ are the completions of integral matrices $S_i$. Let $K/\Q$ be any sufficiently large finite Galois field as in Lemma~\ref{lem-places-derived-open}, also fixing the chosen source models and targets. There is
\[
 k\in\Gcm\cap\Gamma_K\cap\bigcap_{i<n}\ker\rho_i
\]
for which $\rho_n(\sigma k)$ is the completion of an integral isomorphism. The earlier matrices and the restriction of $\sigma$ to $K$ are unchanged.
\end{lemma}
\begin{proof}
Choose $T_0$ from Lemma~\ref{lem-places-cm-quotient} and put $a=T_0^{-1}\rho(\sigma)\in H_n(\Af)$. With $S$ the sum of the previous matrices,
\[
 p_n(a)=T_{0,\mathrm{old}}^{-1}S\in H_{n-1}(\Q).
\]
The right side is rational, and membership in the rational algebraic group follows from its membership after finite-adelic extension. Let $j_n$ be the rational section from Lemma~\ref{lem-places-lowdim-groups}, and set $b=j_n(p_n(a))\in H_n(\Q)$. Then $b^{-1}a\in L_n(\Af)$.

Lemma~\ref{lem-places-derived-open} puts a compact open subgroup of $H_n(\Af)$ in the image of $\Gcm\cap\Gamma_K$. Its intersection with $L_n(\Af)$ contains a compact open subgroup $U$ of $L_n(\Af)$. Each element of $U$ has a preimage in $\Gcm\cap\Gamma_K$ whose action on all old generators is exactly the identity, because $p_n(U)=1$. Shrink $U$ to preserve the integral source lattices; it remains compact open.

Strong approximation applies to $L_n$ by Lemma~\ref{lem-places-lowdim-groups}. Choose
\[
              l\in L_n(\Q)\cap b^{-1}aU,
 \qquad h=bl\in H_n(\Q)\cap aU.
\]
If $L_n=1$, these formulas simply say $a=b$ and $h=a$. Write $h=au$ with $u\in U$, and choose its Galois preimage $k$ as above. Then
\[
 T=T_0h,\qquad
 \widehat T=\rho(\sigma)u=\rho(\sigma k),\qquad
 T_{\mathrm{old}}=S.
\]
The matrix $T$ is rational; its completion and inverse completion preserve the integral source and target lattices. Every entry of $T$ and of its inverse belongs to $\Q\cap\Zhat=\Z$. Thus $T$ is integral unimodular, proving the assertion.
\end{proof}

\subsection{The simultaneous construction and all quotient lattices}
We now prove the theorem, including its specified-element assertion.

\begin{proof}[Proof of Theorem~\ref{thm-places-lowdim}]
There are countably many geometric simple isogeny classes over $\Qb$. Fix an enumeration of algebraic models and take the first representative of each non-CM simple class of dimension at most three. No decidability of these selections is required. Denote the resulting representatives by $A_1,A_2,\ldots$.

Fix bases of their Betti lattices, and of their conjugates, by the following rule. Choose the first algebraic basis of invariant differentials in a fixed countable ordering. Its periods identify $\Lambda_A$ with a full lattice in $\C^{\dim A}$. Among ordered integral bases minimize the sum of the squared Euclidean norms of their period vectors, then break ties by the lexicographic list of their real and imaginary coordinates. Any one basis gives a finite upper bound, below which only finitely many lattice vectors, and hence bases, occur. The minimum exists and the rule is unambiguous.

Start with any nonempty clopen subset of $\Gcm$ and choose inside it a nonempty finite Galois cylinder
\[
 C_0=\{\sigma\in\Gcm:\sigma|_{K_0}=\tau\}.
\]
Require every field $K_n$ below to contain $K_0$. For the specified quartic action take $K_0=P$ and $\tau=(12)(34)$; this cylinder is nonempty because the image of $\Gcm$ in $\Gal(P/\Q)$ is $V_4$, by Section~\ref{sec-places-quartic}. Inductively suppose that a nonempty compact fiber $C_{n-1}$ has fixed the completed matrices of $A_1,\ldots,A_{n-1}$ to integral matrices, as well as a finite Galois restriction. Choose a finite Galois field $K_n$ containing the preceding field, the first $n$ model data, all finite data needed in Lemma~\ref{lem-places-derived-open}, and the $n$th field of a fixed exhaustion of $\Qb$ by finite Galois extensions. Every choice can be made by its first index in the fixed ordering.

Partition $C_{n-1}$ by restriction to $K_n$ and take the first nonempty cylinder $C'_n$. All targets of the first $n$ varieties and their bases are now fixed. For any $\sigma_n\in C'_n$, its right stabilizer is
\[
 \mathcal K_n=\Gcm\cap\Gamma_{K_n}
                    \cap\bigcap_{i<n}\ker\rho_i,
 \qquad C'_n=\sigma_n\mathcal K_n.
\]
This is an equality: the composition identity
$\rho_i(\sigma_n k)=\rho_i(\sigma_n)\rho_i(k)$ holds for $k$ fixing the source model, and the old matrices and finite restriction specify exactly these conditions.

Lemma~\ref{lem-places-relative-integrality} shows that at least one integral matrix on $A_n$ occurs on $C'_n$. Choose the first such matrix in order of maximum absolute entry, then lexicographically. Its fiber $C_n\subset C'_n$ is closed, since the completed transport is continuous; it is compact and nonempty. The sets $C_n$ are nested. Compactness gives an intersection, and the fixed restrictions to the exhausting fields $K_n$ make it a single element $\sigma_*$. It belongs to the original cylinder and preserves every representative lattice. The ordering rules specify it without a computability claim.

For the same $\sigma_*$, Proposition~\ref{prop-places-canonical-cm} gives canonical integral maps on every CM factor. On any product $B$ of representatives and CM varieties take the direct sum map $T_B$. Let $q:B\to A$ be an isogeny to a variety in $\mathcal A_{\le3,\mathrm{CM}}$. Its quotient lattice is
\[
 L_A=q_*^{-1}\Lambda_A,
 \qquad \Lambda_B\subset L_A\subset\tfrac1m\Lambda_B,
 \qquad L_A/\Lambda_B=\ker q\subset B[m](\C)
\]
for a suitable $m$. The completion of $T_B$ is canonical transport, so on the finite quotient it carries $\ker q$ to $\ker(\sigma_*q)$. Therefore it carries $L_A$ onto the corresponding conjugate lattice. It induces the integral map
\[
 T_A=(\sigma_*q)_*T_Bq_*^{-1}:\Lambda_A\xrightarrow{\sim}\Lambda_{\sigma_*A}
\]
with completion $\rho_A(\sigma_*)$.

Completed transport is functorial for each algebraic correspondence and for every tensor, exterior-power and duality operation. Equality after completion is injective on rational linear maps, so it proves independence of the chosen isogeny and decomposition and all the corresponding integral equations. Projector intersection and image lattices are preserved because both the ambient integral lattice and the rational projector are preserved. The Tate map is $1$, since $\sigma_*$ fixes $\Q^{\mathrm{ab}}\subset\Fcm$ and the finite construction chose that Tate map. The Artin maps are $e_u\mapsto e_{\sigma_*u}$. The construction works inside every nonempty clopen subset, proving density. For the quartic starting cylinder, their module equations give the stated comparison of the two real embeddings by Section~\ref{sec-places-diagrams}. This proves the full diagram assertion.
\end{proof}

\section{The exact reduction to proper homology of covers}

This section reduces the all-abelian lattice condition to one tower
of curves. Rational generation by Jacobians alone would leave an
index in the integer lattice. The next lemma removes that index.

\begin{lemma}[An integral Jacobian quotient]\label{lem-places-integral-jacobian}
For every abelian variety $A/\Qb$ there is a smooth projective
connected curve $C/\Qb$ and a homomorphism $q:J(C)\to A$ such that
\[
 q_*:H_1(J(C)(\C),\Z)\longrightarrow H_1(A(\C),\Z)
\]
is surjective. In particular $q$ is surjective with connected kernel.
\end{lemma}
\begin{proof}
An elliptic curve is its own Jacobian, and the zero-dimensional
case is immediate. Suppose $\dim A\ge2$. Choose successive smooth
ample hyperplane sections, defined over $\Qb$, to obtain a smooth
connected curve $C\subset A$. Bertini's theorem gives such a flag.
For every finite etale isogeny $A'\to A$, its inverse image of
$C$ is connected. Indeed the pullbacks of the flag are smooth,
and each is the support of an ample divisor on the preceding
smooth projective connected variety of dimension at least two.
Such a divisor is connected. Induction down the flag proves the
claim. This is the connectedness argument for Jacobian quotients
in \citet[Theorem~10.1 and Lemma~10.3, pp.~33--35]{MilneJV}.

Let $\Lambda'$ be the image of $H_1(C,\Z)$ in
$\Lambda_A$. If it were proper, the nonzero finitely generated
abelian group $\Lambda_A/\Lambda'$ would have a nontrivial finite
quotient. Thus there would be a proper finite-index subgroup
$M\subset\Lambda_A$ containing $\Lambda'$. Choose $n$ with
$n\Lambda_A\subset M$. The subgroup
\[
 H=(n^{-1}M)/\Lambda_A\subset A[n]
\]
is algebraic over $\Qb$. The quotient $A/H$ is an abelian
variety, and multiplication by $n$ factors through an isogeny
$f:A/H\to A$ whose homology image is exactly $M$.
Analytically it is the covering induced by
$V/(n^{-1}M)\to V/\Lambda_A$, $z\mapsto nz$.

The homomorphism $\pi_1(C)\to\pi_1(A)=\Lambda_A$ factors
through $H_1(C,\Z)$, so its image is contained in $M$.
Its action on the fibre $\Lambda_A/M$ of this covering is
therefore trivial. The pullback to the connected curve $C$
is a disjoint union of $[\Lambda_A:M]>1$ copies of $C$,
contradicting the connectedness just proved. Hence
$\Lambda'=\Lambda_A$.

Choose a point $P\in C(\Qb)$. The universal property of the
Jacobian factors $C\to A$, after translation by $-P$, through
a homomorphism $q:J(C)\to A$. The Abel--Jacobi map induces an
isomorphism on integral first homology, by the analytic
construction of the Jacobian. Thus $q_*$ is surjective. A
homomorphism of complex tori is surjective with connected kernel
exactly when its linear map is surjective and its lattice map is
surjective. These hold here, proving the last assertion.
\end{proof}

\begin{proposition}[The curve criterion]\label{prop-places-curve-criterion}
For $\sigma\in\Gcm$, the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sigma\in\Sig$;
\item $\rho_{J(C)}(\sigma)$ carries the integral first homology of
every smooth projective curve $C/\Qb$ onto that of $\sigma C$;
\item the condition in \textup{(ii)} holds for the compactifications
of all connected finite etale covers of
$\mathbf P^1_{\Qb}-\{0,1,\infty\}$.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition implies the second. Conversely, choose $q$ as
in Lemma~\ref{lem-places-integral-jacobian}. For $x\in\Lambda_A$, lift it
to $y\in\Lambda_{J(C)}$. Completed naturality gives
\[
 \rho_A(\sigma)(x)=(\sigma q)_*\rho_{J(C)}(\sigma)(y).
\]
The right side belongs to $\Lambda_{\sigma A}$ by the second
condition. Thus $\rho_A(\sigma)$ gives an integer matrix between
these lattices. Its completion is invertible at every prime, so
its determinant is $1$ or $-1$ and it is an integral isomorphism.
This proves the first condition for every $A$.

Belyi's theorem states that every smooth projective curve over
$\Qb$ admits a finite map to $\mathbf P^1$ unramified outside
$0,1,\infty$ \citep[Theorem~1, p.~1]{Belyi}. Removing the inverse
images of these points gives a finite etale cover, whose smooth
compactification is the original curve. Thus the curves in the
third condition include every curve in the second, up to
isomorphism. The converse implication is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-places-tower-size}]
The equivalence of membership in $\Sig$ with preservation of the integral first homology lattices of all smooth projective curves over $\Qb$, and with those of the smooth compactifications of all connected finite \'etale covers of $\mathbf P^1_{\Qb}\setminus\{0,1,\infty\}$, is Proposition~\ref{prop-places-curve-criterion}. The Borel, Haar-null, and meagre assertions (including their relative forms on every nonempty clopen subset of $\Gcm$) are Proposition~\ref{prop-places-thinness}.
\end{proof}

\subsection{The embedded lattices in the tower}

It is useful to spell out what the last condition tests. Put
$X=\mathbf P^1_\Q-\{0,1,\infty\}$, choose the rational base point
$2$, and identify its geometric topological fundamental group
with a free group $\Pi$ on two generators. Riemann existence
identifies its profinite completion $\widehat\Pi$ with the
geometric etale fundamental group. For an open subgroup
$U\subset\widehat\Pi$, let $C_U$ be the smooth compactification
of its connected finite cover. Set
\[
 \Lambda_U=H_1(C_U(\C),\Z)
       \subset H_1(C_U(\C),\Zhat).
\]
The discrete subgroup $\Pi\cap U$ is the topological fundamental
group of the open cover. Its abelianization, with the peripheral
loops killed, is $\Lambda_U$. The same operation after completion
gives $H_1(C_U,\Zhat)$; the peripheral quotient is torsion-free,
as is also clear from the homology of a compact oriented surface.

The rational base point gives a Galois action on
$\widehat\Pi$. Its induced map on these completed proper
homology groups is exactly $\rho_{J(C_U)}(\sigma)$, using
Abel--Jacobi and Betti--etale comparison. The compatibility
of Jacobians with the abelian etale fundamental group is
\citet[Proposition~9.1 and Corollary~9.6, pp.~30--32]{MilneJV}.
Thus the criterion is preservation of the embedded discrete
lattices $\Lambda_U$ for every finite cover, not simply the
existence of an automorphism of their profinite completions.

Changing the representative of an outer automorphism causes no
ambiguity in this condition. If an inner conjugation is given
by $h\in\widehat\Pi$, choose $p\in\Pi\cap hU$, using density,
and write $h=pu$ with $u\in U$. The conjugation by $u$ is
trivial on the abelianization of $U$, while conjugation by the
discrete word $p$ identifies the discrete covering groups and
their peripheral relations. Hence it preserves the corresponding
proper integer lattices.

The proper condition is deliberately weaker than identifying
every discrete loop. Killing peripheral homology loses data.
Consequently preservation of $\Lambda_U$ for all $U$ has not
here been promoted to an automorphism of the discrete fundamental
group, nor to membership in a mapping-class-group image.

\section{Brauer--Severi bundles and degree-two transport}

We prove Theorem~\ref{thm-places-degree-two} by lifting finite-coefficient
classes to divisor classes on Brauer--Severi bundles.  The argument applies
in every dimension.

\begin{proposition}[Integral degree-two transport]
\label{prop-places-surface-brauer}
Let $g$ be a comparison on the full geometric integral realization diagram,
with Artin action $\sigma\in \Gcm$ and Tate component $1$.
For a smooth projective variety $X/\overline{\mathbf Q}$, put
\[
  M_X=H^2(X(\mathbf C),\mathbf Z)/\operatorname{tors},
\]
and denote the component of $g$ by
\[
  T_X:M_X\xrightarrow{\sim}M_{\sigma X}.
\]
For every prime $\ell$, the map $T_X\otimes\mathbf Z_\ell$ is the
canonical Galois transport
\[
  \rho^2_{X,\ell}(\sigma):
  M_X\otimes\mathbf Z_\ell
  \xrightarrow{\sim}
  M_{\sigma X}\otimes\mathbf Z_\ell
\]
defined by Betti--\'etale comparison.  In particular, the simultaneous
completed transport carries the actual embedded integer lattice $M_X$
onto $M_{\sigma X}$.
\end{proposition}

\begin{proof}
The Artin idempotents reduce the assertion to connected $X$.  We use
Betti--\'etale comparison with finite coefficients, its compatibility with
pullback and Chern classes, and its inverse-limit form with
$\mathbf Z_\ell$ coefficients; see
\cite[\S19, pp.~123--125, including Theorem~19.2;
Theorems~21.1 and~21.5; and \S23]{MilneEtale}.
Since integral singular cohomology is finitely generated, comparison
identifies $M_X\otimes\mathbf Z_\ell$ with
$H^2_{\mathrm{\acute et}}(X,\mathbf Z_\ell)$ modulo its torsion subgroup.
Every root of unity belongs to $\mathbf Q^{\mathrm{cm}}\subset
\Fcm$.  Thus $\sigma$ fixes all roots of unity.  The resulting
identifications of finite Tate twists with constant coefficients are
compatible with $\sigma$, as are the corresponding $\ell$-adic
identifications.  This agrees with the assumed Tate component of $g$.

Fix an integer $n\geq 2$ and a class $v\in M_X$.  Choose a lift
\[
  x\in H^2(X(\mathbf C),\mathbf Z)
\]
of $v$.  Reduce $x$ modulo $n$ and use comparison, with the usual
identification $\mathbf Z/n\mathbf Z(1)\simeq\mu_n$, to obtain
\[
  \xi\in H^2_{\mathrm{\acute et}}(X,\mu_n).
\]
The lift is chosen in full integral cohomology before torsion is
discarded.  In particular, no embedding of $M_X/nM_X$ into
$H^2(X(\mathbf C),\mathbf Z/n\mathbf Z)$ is being assumed.

The Kummer sequence gives
\[
  0\longrightarrow \operatorname{Pic}(X)/n\operatorname{Pic}(X)
  \longrightarrow H^2_{\mathrm{\acute et}}(X,\mu_n)
  \longrightarrow
  H^2_{\mathrm{\acute et}}(X,\mathbf G_m)[n]
  \longrightarrow 0.
\]
Let $\alpha$ be the image of $\xi$ in the last group.  Since $X$ has an
ample invertible sheaf, Gabber's theorem, in the form proved in
\cite[Theorem~1.1]{DeJongGabber}, represents $\alpha$ by an Azumaya
algebra $\mathcal A$ on $X$.  Replacing $\mathcal A$ by a matrix algebra
over $\mathcal A$, we may and do arrange that its degree $d$ is at
least $2$.  Let
\[
  p:Y=\operatorname{SB}(\mathcal A)\longrightarrow X
\]
be its Brauer--Severi bundle.  This is a smooth projective morphism with
geometric fiber $\mathbf P^{d-1}$, so $Y$ is smooth and projective.
The class $p^*\alpha$ vanishes.  Kummer exactness on $Y$ therefore supplies
an invertible sheaf $L$ such that
\[
  p^*\xi=c_{1,n}^{\mathrm{\acute et}}(L)
  \quad\text{in }H^2_{\mathrm{\acute et}}(Y,\mu_n),
\]
where $c_{1,n}^{\mathrm{\acute et}}$ denotes the finite-coefficient
Kummer Chern class.

Under comparison this is equality of the reductions of $p^*x$ and
$c_1(L)$ in $H^2(Y(\mathbf C),\mathbf Z/n\mathbf Z)$.  The integral
coefficient sequence contains the exact sequence
\[
  0\longrightarrow
  H^2(Y(\mathbf C),\mathbf Z)/nH^2(Y(\mathbf C),\mathbf Z)
  \longrightarrow H^2(Y(\mathbf C),\mathbf Z/n\mathbf Z)
  \longrightarrow H^3(Y(\mathbf C),\mathbf Z)[n]
  \longrightarrow 0.
\]
Consequently there is $y\in H^2(Y(\mathbf C),\mathbf Z)$ with
\[
  p^*x-c_1(L)=ny.
\]
Writing a bar for the image in the torsion-free quotient, we obtain
\begin{equation}
  p^*v\equiv\overline{c_1(L)}\pmod{nM_Y}.
  \label{eq-places-brauer-divisor}
\end{equation}
All the data $Y,p,L$ are defined over a finite extension of a number
field.  Thus the required objects, pullback maps and divisor-class maps
belong to the given geometric diagram.

We next check that pullback in degree two is primitive on the free
integer lattices.  In the topological Leray spectral sequence of
$p:Y(\mathbf C)\to X(\mathbf C)$ one has
\[
  R^0p_*\mathbf Z=\mathbf Z,
  \qquad R^1p_*\mathbf Z=0,
  \qquad R^2p_*\mathbf Z=\mathbf Z.
\]
For the last equality, the projective-linear transition maps preserve the
hyperplane generator of $H^2(\mathbf P^{d-1},\mathbf Z)$; here $d\geq 2$
was arranged above.  The low-degree edge sequence is therefore
\[
  0\longrightarrow H^2(X(\mathbf C),\mathbf Z)
  \xrightarrow{p^*}H^2(Y(\mathbf C),\mathbf Z)
  \longrightarrow \mathbf Z
  \xrightarrow{d_3}H^3(X(\mathbf C),\mathbf Z).
\]
The cokernel of $p^*$ is a subgroup of $\mathbf Z$, hence is free.
It follows that $p^*$ identifies the torsion subgroups of the first two
cohomology groups, and that
\[
  p^*:M_X\hookrightarrow M_Y
\]
has torsion-free cokernel.  In particular this map remains injective
after reduction modulo every positive integer.  The same conclusion
holds for $(\sigma p)^*:M_{\sigma X}\hookrightarrow M_{\sigma Y}$.

The comparison $g$ commutes with $p^*$ and sends the divisor class
$\overline{c_1(L)}$ to $\overline{c_1(\sigma L)}$: the divisor-class
map from the Tate object is labelled, and the Tate component is $1$.
Applying $g$ to \eqref{eq-places-brauer-divisor} gives
\[
  (\sigma p)^*T_X(v)
  \equiv\overline{c_1(\sigma L)}
  \pmod{nM_{\sigma Y}}.
\]

Now fix a prime $\ell$ and take $n=\ell^m$, for arbitrary $m\geq 1$.
Canonical Galois transport on full $\ell$-adic degree-two cohomology
commutes with pullback and carries $c_1(L)$ to $c_1(\sigma L)$, since
$\sigma$ acts trivially on the Tate twist.  Apply it to
$p^*x-c_1(L)=ny$, and then pass to the quotients by torsion.  This gives
\[
  (\sigma p)^*\rho^2_{X,\ell}(\sigma)(v)
  \equiv\overline{c_1(\sigma L)}
  \pmod{\ell^m(M_{\sigma Y}\otimes\mathbf Z_\ell)}.
\]
Subtracting the last two congruences and using the primitive pullback
just proved yields
\[
  T_X(v)-\rho^2_{X,\ell}(\sigma)(v)
  \in\ell^m(M_{\sigma X}\otimes\mathbf Z_\ell).
\]
This holds for every $m$.  The intersection of these submodules is zero,
so the two maps agree on $M_X$, and hence on
$M_X\otimes\mathbf Z_\ell$.  This proves the assertion for every prime.
Since $T_X$ is an isomorphism of the actual integer lattices, their
preservation by the simultaneous completed transport follows as well.
\end{proof}

The argument uses the full finite-coefficient Kummer class, including
any torsion contributed by the chosen integral lift.  Neither
$H^2(X(\mathbf C),\mathbf Z)$ nor $H^3(X(\mathbf C),\mathbf Z)$ is
assumed torsion-free.  The Brauer--Severi bundle may depend on the class
and on the modulus, and no assertion that its rational pullback is a
divisor class is needed.

\section{Finite diagrams, whole diagrams and general fields}\label{sec-places-general-fields}

We now allow any characteristic-zero field admitting an embedding in $\C$.
The integral diagram has the convention of Section~\ref{sec-places-diagrams},
with finite extensions viewed as schemes over the ground field. The
algebraic part $k_0$ of $k$ is the subfield of elements algebraic over $\Q$.
The distinction between a finite diagram and its entire integral closure
is essential even when $k$ is countable and has transcendence degree one.

For a geometric variety, the path construction acts on its full
integral singular cohomology before passage to the free quotient,
and gives its actual finite-coefficient cohomology maps. For an
object defined by a rational projector, only its specified lattice
and reductions of that lattice are asserted; a projector is not
reduced at primes dividing its denominator.

\subsection{One path for finitely generated fields}

The following is the integral form of the comparison principle of
\citet[\S4.4, Lemmas~4.12--4.13]{BakkerTsimerman2025}. We give its proof
to include the stated lattice and correspondence conventions.

\begin{proposition}\label{prop-places-finitely-generated}
Suppose that $v,w:k\hookrightarrow\C$ agree on $k_0$. Every finite
smooth-projective correspondence diagram over $k$ has an integral Betti
comparison. If $k/k_0$ is finitely generated, one comparison works on the
entire diagram, including its specified tensor constructions and projector
lattices. These comparisons extend to the real spans of the lattices.
\end{proposition}
\begin{proof}
For a finite diagram choose a finitely generated extension $F/k_0$ inside
$k$ containing its defining coefficients. The field $k_0$ is relatively
algebraically closed in $F$. In characteristic zero $F/k_0$ is therefore
regular; the geometric irreducibility criterion is
\citep[Tag~037P]{StacksPlaces}. Choose a smooth geometrically integral model $S/k_0$ with function
field $F$. After shrinking it, the varieties spread to smooth projective
families and the specified correspondences and identities spread with
them \citep[Tags~01ZM, 01ZP and~0C0C]{StacksPlaces}. The embeddings give two $k_0$-generic complex points: they belong
to every nonempty $k_0$-open subset of $S$. The connected complex manifold
$S(\C)$ is path connected, so a path in the chosen good open joins them.

Smooth proper transport supplies integral cohomology local systems
\citep[Theorem~12.1.1, p.~97]{Arapura2003}.
The relative algebraic cycle classes give morphisms of these local
systems. One can see the latter assertion by resolving the finitely many
cycle supports in characteristic zero
\citep[Theorems~1.0.2--1.0.3, pp.~781--782]{WlodarczykPlaces2005}
and shrinking the base so their resolutions are smooth and proper,
then taking the proper pushforwards
of their fundamental classes. These are the classes of the original
cycles. This resolution definition of the cycle class is recorded in
\citet[\S13.5, following Lemma~13.5.2, p.~110]{Arapura2003}.
Pullbacks and homology pushforwards are morphisms of the fiber-bundle
local systems; fiberwise integral Poincar\'e duality gives the corresponding
cohomology pushforwards. Thus transport respects pullback, proper
pushforward, products and the complex orientation, hence all the stated
correspondence and duality maps
\citep[Theorem~12.3.1 and the following paragraph, pp.~101--102]{Arapura2003}. Quotienting by torsion and taking duals preserve these compatibilities.

For the simultaneous assertion use $F=k$ and one model $S$. The field
$k_0$ is countable, so list all its proper closed subvarieties as $Z_j$.
We show that their complement in $S(\C)$ is path connected. In a complex
coordinate ball of dimension $d>0$, a proper analytic subset is a countable
union of smooth pieces of real dimension at most $2d-2$. For a fixed
point $x$ outside it, an endpoint whose segment from $x$ meets such a piece
lies in the image of
\[
 (z,t)\longmapsto x+t(z-x),\qquad t\geq1.
\]
On countably many bounded coordinate pieces and bounded $t$-intervals
this is a Lipschitz map from a set of dimension at most $2d-1$.
Its image has $2d$-dimensional measure zero. Taking all the pieces and
all $Z_j$ still gives a null set of bad endpoints. Given two points
outside the $Z_j$ in the ball, choose a third outside the bad endpoint
sets for both. The two resulting segments avoid every $Z_j$.
Cover an initial path by a finite chain of overlapping coordinate balls,
choose overlap points outside the $Z_j$, and apply this construction in
each ball. The result is a path $\gamma$ avoiding their entire union.
For $d=0$ the two embeddings already agree.

Every object and every finite list of maps spreads over a nonempty
$k_0$-open subset of $S$, and $\gamma$ lies in all these opens. Its transport
therefore gives one family of maps satisfying every equation. Two choices
of spreading agree after a further shrinking, which still contains
$\gamma$; thus the family is well defined. Specified projector images and
intersections commute with these integral maps. Tensoring with $\R$
proves the final assertion.
\end{proof}

Finite generation is stronger than finite transcendence degree. The next
example shows that replacing one by the other would be false.

\subsection{Finite comparisons without a whole comparison}

\begin{proposition}\label{prop-places-countable-obstruction}
There is a countable algebraically closed subfield $k\subset\C$ of
transcendence degree one over $\Qb$ and two embeddings fixing $\Qb$,
distinct even modulo complex conjugation, whose whole integral abelian
and isogeny diagrams are not isomorphic. Every finite geometric
subdiagram nevertheless has a comparison.
\end{proposition}
\begin{proof}
Choose a real transcendental number $0<r<1$, put $t_0=ir$, and let $k$
be the algebraic closure of $\Qb(t_0)$ inside $\C$. On
$F=\Qb(t_0)$ use the Legendre curve
\[
 E:\quad y^2=x(x-1)(x-t_0).
\]
The circle $t_0\exp(2\pi is)$, $0\leq s\leq1$, avoids $\Qb$: the
absolute value of an algebraic number is algebraic, whereas its radius
is $r$. It winds once around $0$ and not around $1$. Each algebraic
function over $\Qb(t)$ has its finite branch and pole set in $\Qb$.
Continue all branches selected by the inclusion at $t_0$ around this
circle. Continuation preserves field operations, and inverse continuation
gives the inverse. It defines $\tau\in\Gal(k/F)$.

In a suitable oriented integral basis of $\Lambda=H_1(E(\C),\Z)$, the
Legendre monodromy around $0$ is
\[
 T_0=\begin{pmatrix}1&2\\0&1\end{pmatrix}
 \quad\text{\citep[Example~5.2, pp.~16--17]{OSU2024}}.
\]
The same continuation acts on the finite algebraic torsion covers by
$T_0$ modulo every integer. Thus its action on $\widehat\Lambda$ is
$T_0$; equivalently this is the finite-cover comparison in Riemann
existence \citep[Corollary~3.7, p.~10]{OSU2024}.
For $a\in\Zhat$ with $a_2=0$ and $a_p=1$ at every odd prime, the
profinite power $\sigma=\tau^a$ is defined in the closed procyclic
subgroup generated by $\tau$. Its torsion action is
\[
 U=\begin{pmatrix}1&2a\\0&1\end{pmatrix}.
\]
The element $2a$ is not an integer: its $2$-adic component is zero,
while its $3$-adic component is $2$.
Take $v$ to be inclusion and $w=v\sigma$. Both fix $F$, so their
realizations of $E$ are the identical elliptic curve. They are distinct
on torsion and both fix $i$, hence represent different complex places.

Every cyclic subgroup $H\subset E[n]$ is defined over $k$. The quotient
isogeny is, in analytic uniformization, the inclusion
\[
 \Lambda\subset\Lambda_H\subset n^{-1}\Lambda,
 \qquad \Lambda_H/\Lambda=H_v.
\]
At $w$ its lattice is $\Lambda_{H_w}$, with $H_w=UH_v$. A natural
integral comparison with component $A\in\GL_2(\Z)$ on $E$ would
satisfy $A\Lambda_H=\Lambda_{H_w}$: the quotient component has rational
extension forced by the isogeny square, and its integral invertibility
gives equality. Thus $U^{-1}A$ stabilizes every cyclic subgroup modulo
every $n$. The subgroups generated by $e_1,e_2,e_1+e_2$ force it to be
scalar. Uniqueness makes these scalars compatible, so
\[
 A=\lambda U,\qquad \lambda\in\Zhat^\times.
\]
Its diagonal entries are the integer $\lambda$, and $\det A=\pm1$
forces $\lambda=\pm1$. Its upper right entry would then make $2a$
an integer, a contradiction.

A finite diagram descends to a finite extension of $F$, which is
finitely generated over $\Qb$. Proposition~\ref{prop-places-finitely-generated}
gives its comparison. Alternatively, after passing to a finite normal
extension containing its coefficients, $\tau^a$ has the same action as
some integer power $\tau^m$; continuation around the circle $m$ times
directly gives that comparison.
\end{proof}

The elementary obstruction below is the circle-solenoid phenomenon
whose path components are measured by $\Zhat/\Z$;
see \citet[\S1, Lemma~3, p.~3]{ClarkFokkink2002}.
We express it with arithmetic endpoints and then relate it to the
elliptic obstruction.

\begin{proposition}\label{prop-places-path-limit}
A tower of nonempty discrete path torsors can have empty inverse limit.
For the tower of power covers of $\C^\times$ below, its profinite path
torsors have a compatible point. Completed compatibility does not imply
preservation of the embedded integer cohomology lattices.
\end{proposition}
\begin{proof}
Define
\[
 s_n=\sum_{m=1}^{n-1}m!,\qquad
 b\bmod n!=s_n\bmod n!.
\]
Since $s_{n+1}-s_n=n!$, these residues define $b\in\Zhat$. For $n\geq4$
one has $0<s_n<n!/2$ and $s_n\to\infty$. For example the inequality
starts at $s_4=9<12$ and follows inductively from
$s_{n+1}=s_n+n!<(n+1)!/2$. The residues of a fixed nonnegative integer
are eventually constant, and those of a negative integer are eventually
larger than $n!/2$. Thus $b\notin\Z$.

Fix a positive real transcendental $z$. In the tower
$u_{n+1}^{n+1}=u_n$ prescribe endpoints
\[
 v(u_n)=z^{1/n!},\qquad
 w(u_n)=z^{1/n!}\exp(2\pi i s_n/n!).
\]
They define embeddings of $\bigcup_n\Qb(t^{1/n!})$ over the same
embedding $t\mapsto z$. A path between these endpoints exists at every
level. Its image under the $n!$-power map is a loop at $z$ of winding
number congruent to $s_n$ modulo $n!$. A compatible system of homotopy
classes would give a single integer with all these residues, contrary
to $b\notin\Z$. In particular the transition maps on the path torsors
are not all surjective. Shrinking algebraic models cannot make the
generic fibers of these nontrivial finite field extensions geometrically
connected.

For completed winding numbers the element $b$ itself is compatible.
More generally nonempty profinite path torsors with finite compatibility
have a point by compactness; no countability assumption is needed.
They give completed lattice transport. Proposition~\ref{prop-places-countable-obstruction}
exhibits an actual completed transport that cannot arise from a natural
integral comparison, proving the final distinction.
\end{proof}

\begin{remark}[A path tower attached to the elliptic obstruction]
The same empty discrete limit occurs directly in
Proposition~\ref{prop-places-countable-obstruction}. Put
$F=\Qb(t_0)$ and $L_n=F(E[n!])$. Normalize
$U=\mathbf P^1_{\Qb}\setminus\{0,1,\infty\}$ in $L_n$.
These are connected finite etale covers: the torsion of the smooth
elliptic scheme is finite etale, and its splitting cover is again
finite etale. Inclusion and $\sigma$ give compatible points $x_n,y_n$
above $t_0$. Every ordinary path torsor from $x_n$ to $y_n$ is nonempty.
A compatible family would project to one loop class on $U(\C)$.
Its integral Legendre monodromy matrix would agree modulo every
$n!$ with $\left(\begin{smallmatrix}1&2a\\0&1\end{smallmatrix}\right)$,
which has a nonintegral entry. This is impossible. In the completed
fundamental group, the profinite power $\gamma^a$ of the original
circle belongs to all the required path cosets, since it acts on
each $L_n$ as $\tau^a=\sigma$. This gives a second path-limit example,
with the nonintegral completed transport occurring on the very
elliptic curve that supplies the comparison obstruction.
\end{remark}

Grothendieck's path argument on cote~15, scan~221, must therefore be
read with its coefficient convention specified. Its conclusion, stated there for
every countable~$k$, is refuted by Proposition~\ref{prop-places-countable-obstruction}: the transition morphisms
of an exhaustion need not have geometrically connected fibers. The discrete path-limit
inference is refuted by Proposition~\ref{prop-places-path-limit}; the
completed reading has the compactness property just proved but does not
give an integral comparison. We do not resolve the typographical
ambiguity of the superscript by silently changing discrete paths to
completed ones. The earlier unrestricted separation assertion on
scan~207 was already withdrawn by Grothendieck.

\subsection{Distinct places with one whole comparison}

\begin{lemma}\label{lem-places-continuation}
Let $F\subset\C$ be algebraically closed, let $z$ be transcendental
over $F$, and let $\gamma$ be a path from $z$ to $z+1$ in $\C\setminus F$.
Put $k=\overline{F(z)}\subset\C$. Analytic continuation along $\gamma$
gives an automorphism $\eta$ of $k$ fixing $F$ and carrying $z$ to
$z+1$, together with one integral comparison on the entire geometric
diagram for inclusion and $\eta$. It respects the corresponding
finite-coefficient transports and the real spans of the lattices.
\end{lemma}
\begin{proof}
Every nonzero element of $k$ is an algebraic function over $F(t)$. Its branch,
pole and zero sets in the line are finite subsets of $F$. The inclusion
at $z$ selects a unique local branch because the defining separable
polynomial has nonzero discriminant there. Continue it along $\gamma$.
The endpoint is finite; the endpoint value of a nonzero function is
nonzero, since $z+1$ is transcendental over $F$. Analytic continuation
preserves sums, products and algebraic identities. It therefore gives
a field embedding into the algebraic closure of $F(z+1)=F(z)$, namely
$k$. Reverse continuation gives its inverse, proving surjectivity.

Each finite collection of geometric objects and maps descends to a
finite extension $L/F(z)$. Normalize a nonempty open of the line in $L$,
and remove its branch points and the images of the finitely many bad
reduction loci for the collection. All removed points lie in $F$.
The path $\gamma$ lifts uniquely from the sheet selected by inclusion
to the sheet selected by $\eta$. Smooth proper transport on that lift
gives the desired integral maps and respects the relative cycle maps
as in Proposition~\ref{prop-places-finitely-generated}. Enlarging $L$
or the collection leaves them unchanged, by unique path lifting and
functoriality. Hence the same construction satisfies every equation in
the whole diagram, even if there are uncountably many objects.
The finite-cover comparison identifies the finite-coefficient maps
with this same path transport. Tensoring the integral maps gives the
real-span assertion; the specified rational projector lattices are
preserved as well.
\end{proof}

\begin{proposition}
Distinct complex places with isomorphic whole integral geometric
diagrams occur on a countable algebraically closed field of
transcendence degree one over $\Qb$. They also occur on $k=\C$ itself.
On $\C$ there are, in addition, two places fixing $\Qb$ whose integral
abelian and isogeny diagrams are not isomorphic.
\end{proposition}
\begin{proof}
For the countable positive example choose a real transcendental $r$,
take $F=\Qb$, $z=ir$, and use the horizontal segment $ir+[0,1]$.
Every point on it has imaginary part $r$, so it avoids $\Qb$.
Apply Lemma~\ref{lem-places-continuation}. The two embeddings are
distinct on $z$ and both fix $i$, so they are not conjugate.

For the positive example on $\C$, choose a transcendence basis $B$ of
$\R/\Q$ and $r\in B$. Let $F$ be the algebraic closure of
$\Q(B\setminus\{r\})$ inside $\C$. It is conjugation-stable, and $r$
is transcendental over $F$. The imaginary part of each element of $F$
belongs to $F\cap\R$, so the segment $ir+[0,1]$ avoids $F$.
Moreover $\C$ is algebraic over $F(r)=F(ir)$, hence
$\overline{F(ir)}=\C$. Lemma~\ref{lem-places-continuation} supplies
the required automorphism and the entire comparison. It fixes $\Qb$
and $i$ and moves $ir$.

For the negative example, extend the automorphism $\sigma$ in
Proposition~\ref{prop-places-countable-obstruction} to $\C$ by first
fixing a transcendence basis of $\C/k$ and then extending through the
algebraic closure. A whole integral comparison on $\C$ would restrict
to the forbidden comparison on the original countable abelian diagram.
Every finite subdiagram still has a comparison by
Proposition~\ref{prop-places-finitely-generated}. Thus neither
countability nor uncountability determines the answer.
\end{proof}

These constructions prove Theorem~\ref{thm-places-general-fields}.
They refute an extension of the plain separation expectation to all
fields of finite transcendence degree. The number-field question on
cote~15, scan~223, retains its own hypotheses and is not refuted by a
transcendental example. Adding Hodge filtrations changes the problem:
the integral Hodge structure of an elliptic curve reconstructs its
complex torus, so varying a labelled elliptic $j$-invariant can recover
the embedding. The enriched essential-image question is separate from
the plain comparisons established here.

\section{What remains open}
The unresolved all-abelian question for the quartic is now precise. With $P$ and the labelled roots of Theorem~\ref{thm-places-lowdim}, it asks whether
\begin{equation}\label{eq-places-open-quartic}
             \{\sigma\in\Sig:\sigma|_P=(12)(34)\}\ne\varnothing.
\end{equation}
Theorem~\ref{thm-places-lowdim} constructs one element with that action preserving all lattices generated by simple factors of dimension at most three and arbitrary CM factors. To prove \eqref{eq-places-open-quartic}, one must extend the simultaneous construction through every remaining simple non-CM isogeny class. The exact relative step is Lemma~\ref{lem-places-relative-integrality}. Beyond the proved dimension range, its hypotheses require arithmetic control of the joint derived groups, their forgetting kernels and the image after fixing $\Fcm$. General Mumford--Tate equality alone does not establish their simple connectedness or the required relative integral intersection.

Conversely, disproving \eqref{eq-places-open-quartic} requires excluding every extension of the root exchange. The elliptic construction in Section~\ref{sec-places-quartic} excludes some extensions, and the thinness theorem excludes almost all with respect to Haar measure, but neither excludes all. A Haar-null subgroup can meet a prescribed clopen set; the low-dimensional theorem illustrates why the quantifier matters here.

Proposition~\ref{prop-places-curve-criterion} gives an equivalent condition on proper integral homology of all covers of the three-punctured line. A possible rigidity argument would have to promote this condition to a restrictive discrete or mapping-class action. Matsumoto and Tamagawa's intersection theorem concerns the arithmetic and profinite mapping-class images for affine hyperbolic curves with rational punctures \citep[Theorem~1.1, p.~2]{MatsumotoTamagawa}. The missing implication is from the integral proper-homology premise to that mapping-class image. The cited theorem does not supply it.

A positive answer to \eqref{eq-places-open-quartic} would extend to geometric objects of absolute-Hodge abelian type by Proposition~\ref{prop-places-abelian-type}. Extending to the full pure geometric diagram would still require the cohomology and correspondences of arbitrary smooth projective varieties. Theorem~\ref{thm-places-degree-two} forces canonical completed transport in degree two on that diagram, but no particular variety is proved here to obstruct the specified quartic action.

A negative all-abelian answer would not produce a finite test of Proposition~\ref{prop-places-finite-comparison}: every such finite diagram already admits an integral comparison. The finite CM compactness proof has a different hypothesis: compactness of the real polarized CM centralizer. Without the CM condition that centralizer can be noncompact.

For the universal separation problem, write $I_{\mathrm{pure}}$ for the Artin image of the full geometric diagram. The remaining assertions are
\[
             I_{\mathrm{pure}}\stackrel{?}=\{1,c\},
             \qquad \Sig\stackrel{?}=\{1\}
\]
for the full geometric and abelian diagrams respectively. Grothendieck's separate question whether every torsor comes from a place, and his later Hodge-enriched essential-image question, are not answered by these injectivity calculations.

\section{A step in the proof of Charles's Proposition 5}\label{sec-places-charles-repair}
The inference from the two restriction kernels to the vanishing of a degree-two class in the proof of \citet[Proposition~5, author p.~12]{Charles} can be replaced by the following argument. It retains the complete graded-algebra-isomorphism data already available in that proof and gives the precise vanishing needed for the cited theorem.

The setup, on printed pages \(2\) and \(11\)--\(12\), is
\[
B=A\times A,\qquad Y=B\times\mathbf P^N,\qquad
\pi:X=\operatorname{Bl}_{\coprod_{k=1}^5 Z_k}(Y)\longrightarrow Y.
\]
Here \(A\) is an abelian surface, every \(Z_k\) has complex dimension \(2\), the centers are pairwise disjoint, and their common codimension is \(c=N+2\). Let \(D_k\) denote the exceptional divisors and \(h\) the pullback of the hyperplane class. The same notation applies to the conjugate construction.

\paragraph{An explicit obstruction to the restriction-kernel inference.}
Let \(p_1,p_2:A\times A\to A\) be the projections, and choose \(0\ne u\in H^1(A,\mathbf R)\). Define
\[
\beta=p_1^*u\smile p_2^*u\in H^2(A\times A,\mathbf R).
\]
Under the K\"unneth isomorphism, \(\beta\) is \(u\otimes u\) in the direct summand
\[
H^1(A,\mathbf R)\otimes H^1(A,\mathbf R)
\subset H^2(A\times A,\mathbf R),
\]
so \(\beta\ne0\). To check this without a dimension assertion, choose a linear functional \(\lambda:H^1(A,\mathbf R)\to\mathbf R\) with \(\lambda(u)=1\); then \((\lambda\otimes\lambda)(u\otimes u)=1\).

For the factor inclusions \(i_1(a)=(a,0)\) and \(i_2(a)=(0,a)\), and the diagonal \(d(a)=(a,a)\), pullback gives
\[
i_1^*\beta=i_2^*\beta=0,\qquad
d^*\beta=u\smile u=0.
\]
The last equality follows from graded commutativity over \(\mathbf R\). Thus degree-two restriction to either factor, both factors, or the first factor and diagonal does not imply vanishing. This covers the literal restriction-kernel inference used at the indicated step of the proof. It does not assert that \(\beta\) can occur as the image of the hyperplane class under the full graded-ring isomorphism: the next argument uses precisely that additional information.

\paragraph{The required vanishing from the hyperplane relation.}
Let \(\gamma:H^*(X,\mathbf R)\to H^*(X',\mathbf R)\) be the graded algebra isomorphism under consideration. Earlier parts of Charles's proof identify the exceptional lines individually and the subalgebra pulled back from \(B\). Dividing \(\gamma(h)\) by its nonzero hyperplane coefficient, one may write
\[
\eta=h'+\pi'^*\alpha+\sum_{k=1}^5\lambda_k[D'_k],
\qquad \alpha\in H^2(B',\mathbf R).
\]
This is an actual scalar division by a nonzero real coefficient. Since \(h^{N+1}=0\) and \(\gamma\) preserves products,
\[
\eta^{N+1}=0.
\]
The preceding calculation with the first four exceptional divisors already gives \(\lambda_1=\cdots=\lambda_4=0\). The argument below works even before discarding them, but retaining that reduction gives
\[
\eta=h'+\pi'^*\alpha+\lambda_5[D'_5].
\]

Let \(j:D'_5\hookrightarrow X'\), let \(q:D'_5\to Z'_5\) be the exceptional projective bundle, and let \(i:Z'_5\hookrightarrow Y'\). Its fibers have complex dimension \(c-1=N+1\). If \(\xi=c_1(\mathcal O_{D'_5}(1))\), the self-intersection formula gives
\[
[D'_5]^r=j_*((-\xi)^{r-1}),\qquad r\ge1.
\]
For \(1\le r\le N+1=c-1\), the projection formula and integration over the projective-bundle fibers imply
\[
\begin{aligned}
\pi'_*\bigl([D'_5]^r\smile\pi'^*b\bigr)
&=i_*q_*\bigl((-\xi)^{r-1}\smile q^*i^*b\bigr)\\
&=i_*\bigl(q_*((-\xi)^{r-1})\smile i^*b\bigr)=0.
\end{aligned}
\]
Indeed, \(r-1<c-1\), so the degree of the power of \(\xi\) is too small to integrate nontrivially along a fiber. This also describes the usual projection to the base summand of blowup cohomology: \(\pi'_*\pi'^*=\mathrm{id}\), because \(\pi'\) has degree \(1\), and \(\pi'_*\) kills the indicated exceptional summands.

Every term of \(\eta^{N+1}\) involving \([D'_5]\) has exponent in this range. Applying \(\pi'_*\) therefore gives the equality in the cohomology of \(Y'=B'\times\mathbf P^N\)
\[
(h+\alpha)^{N+1}=0.
\]
Project this equality under K\"unneth to
\[
H^2(B',\mathbf R)\otimes H^{2N}(\mathbf P^N,\mathbf R).
\]
The projection is exactly
\[
(N+1)\,\alpha\otimes h^N=0.
\]
The terms with more than one factor of \(\alpha\) have a different degree on \(B'\), and the pure term \(h^{N+1}\) is zero. The class \(h^N\) is a nonzero basis of \(H^{2N}(\mathbf P^N,\mathbf R)\), and \(N+1\) is invertible in \(\mathbf R\). Hence \(\alpha=0\), as required. This proves the missing vanishing without the invalid restriction-kernel inference.

\paragraph{The remaining exceptional coefficient.}
For completeness, the same decomposition also proves the next step rather than leaving it implicit. Now
\[
\eta=h'+\lambda_5[D'_5],\qquad \eta^{N+1}=0.
\]
The blowup decomposition is
\[
H^m(X',\mathbf R)
=\pi'^*H^m(Y',\mathbf R)
\oplus\bigoplus_{k=1}^5\ \bigoplus_{s=1}^{c-1}
j_{k*}\bigl(\xi_k^{s-1}q_k^*H^{m-2s}(Z'_k,\mathbf R)\bigr).
\]
In degree \(m=2N+2\), the term with \(r=N+1\) in the expansion of \(\eta^{N+1}\) has component
\[
(-1)^N\lambda_5^{N+1}\in
H^0(Z'_5,\mathbf R)
\]
in the summand indexed by \(s=N+1\). Every term with \(r<N+1\) belongs to a different exceptional summand, and the pure hyperplane term is zero. Thus \(\lambda_5^{N+1}=0\), whence \(\lambda_5=0\). The hyperplane line is recovered. The remaining graph-recovery maps in Proposition~\(6\) and the sign obstruction of Proposition~\(3\) then give the cited consequence.

{\raggedright

}
\end{document}